\documentclass[a4paper,11pt]{article}
\usepackage[margin=.95in,top=.9in,bottom=.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,microtype}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdftitle={Makespan minimization on identical machines: a single-exponential approximation scheme}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\Pmax}{P\|C_{\max}}
\title{Makespan minimization on identical machines\\
\large A single-exponential approximation scheme}
\author{Klaus Jansen, University of Kiel}
\date{6 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study makespan minimization for $n\ge1$ independent jobs with positive integer processing times on an arbitrary number of identical machines. For $0<\varepsilon\le1$, we give a deterministic $(1+\varepsilon)$-approximation scheme that returns an assignment of all jobs in $2^{O(1/\varepsilon)}+O(n)$ arithmetic operations. This improves the previous bound of $2^{O((1/\varepsilon)\log(1/\varepsilon))}+O(n)$ due to Jansen. The dynamic program preserves the total number of jobs in each short processing-time interval at every partition of the machines. Within one interval it groups similar sizes, replaces each group by its mean, and begins recording an individual group count at the first depth where the average number of its jobs per part is sufficiently small. A fractional assignment within each interval recovers the prescribed multiplicities before the final rounding to whole jobs. The classical reduction of Chen, Jansen, and Zhang implies that, under the Satisfiability Hypothesis (SH), no deterministic scheme has bit running time $2^{O((1/\varepsilon)^{1-\delta})}|I|^{O(1)}$ for any fixed $0<\delta<1$, where $|I|$ is the total binary input length.

\end{abstract}

{\bf AI Use.} The development of this work involved extensive and iterative discussions with OpenAI's ChatGPT (Astra 6.2). The author formulated the research question, provided many of the underlying mathematical and algorithmic ideas, identified relevant techniques and connections to previous research, and guided the overall direction of the investigation.
ChatGPT also assisted in organizing the
presentation and preparing portions of the manuscript in LaTeX. The author takes full responsibility for the scientific content, mathematical correctness, originality, and conclusions of the manuscript.

\section{Introduction}

In $\Pmax$, there are $n\ge1$ jobs and $m\ge1$ identical machines. Job $j$ has an integer processing time $p_j\ge1$ and must run without interruption on one machine. All jobs are available at time zero. Fractional sizes in examples can be read in rescaled units. Multiplying all processing times by a common denominator gives integer input and preserves the approximation ratio. The load of a machine is the sum of its assigned processing times. Starting the jobs on each machine consecutively at time zero gives a schedule whose makespan is the largest load. Let $\OPT$ denote the minimum makespan. The number of machines is part of the input.

Let $0<\varepsilon\le1$. An efficient polynomial-time approximation scheme (EPTAS) returns a schedule of makespan at most $(1+\varepsilon)\OPT$ in time $f(1/\varepsilon)$ times a polynomial in the input length whose degree is independent of $\varepsilon$. We consider the ordinary input with one processing time per job. Logarithms in the paper have base two unless specified otherwise.

\begin{theorem}\label{thm:main}
For $\Pmax$ there is a deterministic EPTAS which returns an assignment of all jobs with makespan at most $(1+\varepsilon)\OPT$ in
\[
                         2^{O(1/\varepsilon)}+O(n)
\]
arithmetic operations. The arithmetic model permits exact rational arithmetic, comparisons, floor, and integer array indexing. For binary-encoded integer processing times and rational $\varepsilon$, the algorithm uses $2^{O(1/\varepsilon)}+O(|I|^3)$ bit operations on a logarithmic-cost random-access machine, where $|I|$ includes the encoding of $\varepsilon$. All constants are independent of $n,m,\varepsilon$.
\end{theorem}

Jansen~\cite{jansen-eptas} gives an arithmetic running time of $2^{O((1/\varepsilon)\log(2/\varepsilon))}+O(n)$ for identical machines. Theorem~\ref{thm:main} removes the factor $\log(2/\varepsilon)$ from the exponent while retaining the additive linear dependence on $n$. The algorithm outputs one machine index for each original job. At most $n$ machines are needed, so we may assume $1\le m\le n$.

\paragraph{Related approximation schemes.}
Hochbaum and Shmoys~\cite{hs} gave a polynomial-time approximation scheme based on testing a candidate makespan. Alon, Azar, Woeginger, and Yadid~\cite{aawy} gave an EPTAS for identical machines. Jansen~\cite{jansen2010} gave an EPTAS for machines of different speeds, which includes identical machines by setting all speeds equal. Jansen, Klein, and Verschae~\cite{jkv} showed that one can restrict the combinations of job sizes used on machines in a near-optimal schedule. This gave a running time of $2^{O((1/\varepsilon)\log^4(2/\varepsilon))}+O(n\log(2n))$ for identical machines. Jansen and Rohwedder~\cite{jr} used discrepancy bounds to divide the columns of an integer program into two parts. Berndt, Deppert, Jansen, and Rohwedder~\cite{bdjr} combined a more compact integer program with rounding on geometrically increasing intervals. The scheme in~\cite{jansen-eptas} also applies to uniform machines, on which a job of processing requirement $p_j$ takes time $p_j/s_i$ at speed $s_i$. Its bound assumes that the fastest $\min\{m,n\}$ machines are supplied. Selecting them from the full list takes $O(m)$ additional operations. The table compares running times for identical machines under the computational models of the respective papers. Here $0<\varepsilon\le1/2$. Section~\ref{sec:runtime} explains how, in the bounds of Jansen and Rohwedder and of Berndt, Deppert, Jansen, and Rohwedder, a factor polynomial in $\log(2n)$ multiplying the exponential term can be absorbed into the displayed sum.
\begin{center}
\small
\begin{tabular}{@{}p{.39\linewidth}ll@{}}
\toprule
Authors & Year & Running time for $\Pmax$\\
\midrule
Dorit S. Hochbaum and David B. Shmoys~\cite{hs} & 1987 & $(n/\varepsilon)^{O(1/\varepsilon^2)}$\\[2pt]
Noga Alon, Yossi Azar, Gerhard J. Woeginger, and Tal Yadid~\cite{aawy} & 1998 & $2^{2^{O((1/\varepsilon)\log(1/\varepsilon))}}+O(n)$\\[2pt]
Klaus Jansen~\cite{jansen2010} & 2010 & $2^{O((1/\varepsilon^2)\log^3(1/\varepsilon))}+n^{O(1)}$\\[2pt]
Klaus Jansen, Kim-Manuel Klein, and Jos\'e Verschae~\cite{jkv} & 2016/2020 & $2^{O((1/\varepsilon)\log^4(1/\varepsilon))}+O(n\log(2n))$\\[2pt]
Klaus Jansen and Lars Rohwedder~\cite{jr} & 2019/2023 & $2^{O((1/\varepsilon)\log^2(1/\varepsilon))}+O(n)$\\[2pt]
Sebastian Berndt, Max A. Deppert, Klaus Jansen, and Lars Rohwedder~\cite{bdjr} & 2022 & $2^{O((1/\varepsilon)\log(1/\varepsilon)\log\log(2/\varepsilon))}+O(n)$\\[2pt]
Klaus Jansen~\cite{jansen-eptas} & 2026, arXiv & $2^{O((1/\varepsilon)\log(1/\varepsilon))}+O(n)$\\[2pt]
New Result  & Theorem~\ref{thm:main} & $2^{O(1/\varepsilon)}+O(n)$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Conditional lower bound.}
Chen, Jansen, and Zhang~\cite{cjz} proved a lower bound for identical machines by reducing 3-SAT to the decision whether an integer makespan $K$ is feasible. Setting $\varepsilon=1/(K+1)$ makes a $(1+\varepsilon)$-approximation distinguish makespan at most $K$ from makespan at least $K+1$. Section~\ref{sec:hard} recalls the resulting bit running-time lower bound under the Satisfiability Hypothesis (SH), equivalently Weak ETH~\cite{stearnshunt,sh}, as stated by Jansen~\cite[Theorem~13.1]{jansen-eptas}.

\paragraph{Main algorithmic ideas.}
Our improvement uses three ideas. The first is a rounding step that averages processing times. Fix a candidate makespan $T$. After setting aside small jobs and rounding the remaining processing times upwards, we divide the rounded sizes into intervals of width $O(\varepsilon T)$. The \emph{multiplicity} of a size is the number of jobs having that size. Within each interval, we group nearby sizes of comparable multiplicity and replace the processing time of every job in a group by the average over all jobs in that group. Thus a size occurring ten times enters the average ten times. This replacement preserves the total processing time of the group. To control the load on an individual machine, we also bound how much the sum of the $q$ smallest processing times in the group can increase, for every $q$.

The second idea concerns the information stored in the dynamic program. We use a binary tree whose root represents all machines. Its two children represent the two parts of a partition of these machines, and we continue partitioning in the same way. At depth $i$ there are $2^i$ parts. We construct one table for this depth. Each entry describes a possible assignment for one part by specifying its number of machines, its number of jobs from each processing-time interval, and the multiplicities of selected individual sizes after averaging. The distinction between an interval and an individual size is essential. The earlier scheme~\cite{jansen-eptas} distinguishes $O((1/\varepsilon)\log(2/\varepsilon))$ rounded sizes. Even a constant number of choices for each size, considered independently, gives a logarithmic factor in the exponent. Our table preserves the number of jobs from every interval at every depth. For an individual size of multiplicity $b$, however, we begin recording its multiplicity in a part only when the average $b/2^i$ is sufficiently small. From that depth onwards, the multiplicities in the two children must sum to the multiplicity in their parent. Moreover, for sizes whose averages are very small, we bound how many jobs of all these sizes together can belong to one part. Averaging reduces the number of sizes to distinguish, and this joint bound reduces the number of ways their multiplicities can occur together. The resulting table has only $2^{O(1/\varepsilon)}$ possible entries at each depth.

The third idea is how to recover an assignment of the original jobs. Suppose the dynamic program assigns $r$ jobs from an interval to a particular machine. We reserve $r$ positions on that machine for jobs from the interval and call these positions \emph{slots}. Because the two children always preserve their parent's total for the interval, the number of slots over all machines equals the number of input jobs in the interval. Individual sizes can still have too many or too few slots. We first construct a fractional assignment in which each input job from the interval is assigned in full and the fractions assigned to each slot sum to one. The load estimate uses both the bound on the discrepancy in each multiplicity and the width of the interval. In particular, replacing a fraction $\rho$ of one job by the same fraction of another job from that interval increases the load by at most $\rho$ times the interval width. We then round the fractional assignment to one whole job per slot and finally insert the small jobs. This recovery step is what allows the dynamic program to omit individual multiplicities while still returning a schedule of all jobs in $2^{O(1/\varepsilon)}+O(n)$ arithmetic operations.

\paragraph{Techniques from previous work.}
We use the method of Hochbaum and Shmoys~\cite{hs} to test a proposed makespan $T$. For the initial rounding, we use the processing-time intervals $[b,2b]$ of Berndt, Deppert, Jansen, and Rohwedder~\cite{bdjr} and round each processing time upwards within its interval. Our dynamic program builds on the recursive partitioning method of Jansen and Rohwedder~\cite{jr} and the discrepancy bound of Beck and Fiala~\cite{bf}. We apply these results to the machines of a feasible schedule, keeping each machine together with all jobs assigned to it. They show that the machines can be partitioned into two parts so that the number of machines, the number of jobs from each interval, and the multiplicities of individual sizes in either part are all close to half their respective totals. These bounds determine which entries the dynamic program must consider.

For reconstruction, we use the slot-rounding result of Buchem, Rohwedder, Vredeveld, and Wiese~\cite[Lemma~11 of the full version]{brvw}. We group together machines for which the dynamic program prescribes the same numbers of slots of each representative size. We first construct a fractional assignment that uses every job from the retained intervals in full, even when the number of slots labeled with an individual size differs from its input multiplicity. Applying the slot-rounding result to each group as a whole gives it the prescribed number of whole jobs from each interval and increases its total load by at most one interval width. We then distribute these jobs among the individual machines in rounds, using the rule of Coffman and Sethi~\cite{coffman-sethi} in the form given by Vil\`a and Pereira~\cite[Algorithm~1]{vila-pereira}. Each round takes jobs from a single interval, one job for each machine in the group. We order the machines by increasing current load and the jobs by decreasing processing time, then assign the first job to the first machine, the second job to the second machine, and so on. Thus every machine receives its prescribed number of jobs from each interval. Since the largest and smallest jobs in a round differ by at most one interval width, the loads of any two machines in the group also differ by at most one interval width after every round.

\paragraph{Organization.}
Section~\ref{sec:prep} prepares the trial makespans. Section~\ref{sec:means} proves the two rounding lemmas and constructs the representative sizes. Sections~\ref{sec:table} and~\ref{sec:count} give the dynamic program and bound its running time. Section~\ref{sec:recover} reconstructs the schedule of original jobs and proves the approximation ratio and running time. Section~\ref{sec:hard} recalls the known conditional lower bound. Section~\ref{sec:conclusion} summarizes the results and open questions. Appendix~\ref{sec:pivot} gives an integer implementation of the slot-rounding step.
\section{Description of the algorithm}\label{sec:prep}

Each processing time $p_j$ is a positive integer, and the accuracy parameter $\varepsilon$ is a rational number with $0<\varepsilon\le1$. The input has $n\ge1$ jobs and $m\ge1$ identical machines. The algorithm assigns each job to one machine. Let $\OPT$ denote the minimum makespan. We may assume $m\le n$, since a schedule needs at most one machine per job.

The algorithm first sets aside the small jobs and rounds the processing times of the remaining jobs. It then tests candidate makespans using the multiplicities of the rounded processing times. For each candidate, a dynamic program combines assignments for small collections of machines into an assignment for all $m$ machines. We first describe these steps in execution order. We then define the processing-time classes used by the test and describe the dynamic program.

\subsection{The algorithm}
\paragraph{Step 1. Bound the optimum and set aside the small jobs.}
Let $P=\sum_{j=1}^n p_j$, let $p_{\max}=\max_j p_j$, and set $T_0=\max\{p_{\max},P/m\}$. Every schedule needs time at least $p_{\max}$ for the longest job and at least $P/m$ for all the work. Hence $T_0\le\OPT$.

For the upper bound, consider Graham's list scheduling algorithm~\cite{graham}. It assigns each successive job to a machine of minimum current load. Let $j$ be a job that finishes at the makespan of the resulting schedule. Before $j$ is assigned, the total work already assigned is at most $P-p_j$. The minimum machine load is therefore at most $(P-p_j)/m$. Job $j$ finishes by time
\[
 (P-p_j)/m+p_j=P/m+(1-1/m)p_j\le(2-1/m)T_0.
\]
Thus $T_0\le\OPT\le2T_0$. Computing $P$ and $p_{\max}$ suffices to obtain this search interval. Set aside the jobs with $p_j\le\varepsilon T_0$. We call the jobs with $p_j>\varepsilon T_0$ the \emph{retained jobs}.

\paragraph{Step 2. Round the retained processing times upwards.}
Let $k=\lceil13/\varepsilon\rceil$ and $a_0=T_0/k$. For each $b=2^s a_0$, where $s$ is a nonnegative integer, the rounding values in $[b,2b]$ are
\[
 b,\quad b+b/k,\quad b+2b/k,\quad\ldots,\quad 2b.
\]
The distance between consecutive values is $b/k$. Their ratio is at most $1+1/k$, since $(v+b/k)/v=1+b/(kv)\le1+1/k$ for $v\ge b$. The endpoint $2b$ is also the first value of the next interval.

For each retained job $j$, choose the unique $b_j=2^sa_0$ such that $b_j\le p_j<2b_j$. This is possible because $p_j>\varepsilon T_0\ge a_0$. Round $p_j$ up to the nearest multiple of $b_j/k$. Thus
\[
 p'_j=\alpha_j b_j/k,\qquad \alpha_j=\left\lceil kp_j/b_j\right\rceil .
\]
The definition of the ceiling gives $kp_j/b_j\le\alpha_j<kp_j/b_j+1$. Multiplying by $b_j/k$, we obtain $p_j\le p'_j<p_j+b_j/k$. Since $b_j\le p_j$, this implies $p'_j\le(1+1/k)p_j$.

For each rounded value $v$, store the list of jobs rounded up to $v$. The length of this list is the \emph{multiplicity} of $v$. The algorithm rounds the jobs once and uses the same lists for every candidate makespan.

\paragraph{Step 3. Test a candidate makespan $T$.}
Fix $T\in[T_0,2T_0]$. Suppose the original jobs admit a schedule of makespan at most $T$. Step~2 increases each retained processing time by a factor of at most $1+1/k$. Thus, on every machine of that schedule, the sum of the retained rounded processing times is at most $(1+1/k)T$.

Choose the time unit $\Delta$ so that this last bound becomes $k$. For each retained job $j$, define its \emph{scaled processing time} $p''_j$ by
\[
 \Delta=(1+1/k)T/k,\qquad p''_j=p'_j/\Delta.
\]
Every retained job satisfies $1<p''_j\le k$. For the lower bound, $T\le2T_0$ and $1+1/k\le2$ give $\Delta\le4T_0/k$. By the choice of $k$, $4/k\le4\varepsilon/13<\varepsilon$. Hence $\Delta<\varepsilon T_0<p_j\le p'_j$, which gives $p''_j>1$. For the upper bound, $p_j\le T_0\le T$, so Step~2 gives $p'_j\le(1+1/k)T=k\Delta$. Therefore $p''_j\le k$.

The test groups the jobs according to which interval $(1,2],(2,3],\ldots,(k-1,k]$ contains $p''_j$. Within each interval, Section~\ref{sec:means} replaces certain groups of processing times by their means. The dynamic program described in Section~\ref{sec:dpoverview} tests the resulting instance. Section~\ref{sec:table} proves that every $T\ge\OPT$ is accepted. Consequently, a rejected candidate is strictly below $\OPT$.

\paragraph{Step 4. Select a candidate by binary search.}
Use the candidates $T_i=(1+i/k)T_0$ for $i=0,\ldots,k$. Test $T_0$ first. If it is accepted, select it. Otherwise take $T_0$ as the rejected lower endpoint and test $T_k=2T_0$. The latter is accepted because $2T_0\ge\OPT$.

While the endpoint indices differ by more than one, test the candidate at their middle index, rounded down. On rejection replace the lower endpoint. On acceptance replace the upper endpoint. When the indices are consecutive, select the upper candidate. This takes at most $2+\lceil\log_2 k\rceil$ tests.

If the final endpoints are $T_\ell$ and $T_{\ell+1}$, then $T_\ell<\OPT$ because $T_\ell$ was rejected. Consecutive candidates differ by $T_0/k$. Hence the selected candidate satisfies
\[
 T_{\ell+1}<\OPT+T_0/k\le(1+1/k)\OPT .
\]
If $T_0$ was accepted in the first test, the same upper bound follows from $T_0\le\OPT$.

\paragraph{Step 5. Assign the original jobs.}
For the selected candidate, use the assignments stored by the dynamic program and the lists from Step~2 to assign the retained original jobs. Section~\ref{sec:recover} gives this construction and proves its makespan bound.

Finally, insert the jobs set aside in Step~1. While a job remains, the total work assigned so far is less than $P$. Some machine therefore has current load at most $P/m$. Assign the next job to such a machine. Its processing time is at most $\varepsilon T_0$, so its completion time is at most $P/m+\varepsilon T_0\le(1+\varepsilon)\OPT$.

\subsection{Processing-time classes and their bounds}
Fix one candidate $T$. Recall that $p'_j$ is the rounded processing time of job $j$ and that $p''_j=p'_j/\Delta$ is its scaled processing time for this candidate.

For $a=1,\ldots,k-1$, define \emph{class $a$} to be the set
\[
J_a=\{j\text{ retained}:a<p''_j\le a+1\}
=\{j\text{ retained}:a\Delta<p'_j\le(a+1)\Delta\}.
\]
The two descriptions agree because $p'_j=\Delta p''_j$. Each retained job belongs to exactly one class. Let $V_a=\{p'_j:j\in J_a\}$. Thus $J_a$ is a set of jobs, whereas $V_a$ is the set of their distinct rounded processing times. A value shared by several jobs appears only once in $V_a$.

For each class index $a$, let $u(a)$ be the largest power of two at most $k/a$. For each power of two $u\in\{1,2,4,\ldots\}$, let
\[
 A_u=\{a\in\{1,\ldots,k-1\}:u(a)=u\}.
\]
The elements of $A_u$ are class indices. The jobs belonging to those classes form the set $\bigcup_{a\in A_u}J_a$, and their distinct rounded processing times form the set $\bigcup_{a\in A_u}V_a$.

For a subset $X$ of the retained jobs, write $c_a(X)=|X\cap J_a|$ and $W(X)=\sum_{j\in X}p''_j$. Thus $c_a(X)$ counts the jobs of $X$ in class $a$, and $W(X)$ is the total scaled processing time of the jobs in $X$.

The next lemma bounds the number of different processing times that the algorithm must distinguish. It also relates the class counts of an assignment to its total processing time.

\begin{lemma}[Bounds for the processing-time classes]\label{lem:classes}
For every candidate $T\in[T_0,2T_0]$, the following statements hold.
\begin{enumerate}
\item For each $a\in\{1,\ldots,k-1\}$, class $a$ contains at most $1+2k/a$ distinct rounded processing times.
\item For each power of two $u$, the set $A_u$ contains at most $\lfloor k/u\rfloor$ class indices. Each class indexed by $A_u$ contains at most $5u$ distinct rounded processing times. Together these classes contain at most $5k$ distinct rounded processing times: $|\bigcup_{a\in A_u} V_a|\le5k$.
\item For every subset $X$ of the retained jobs,
\begin{equation}\label{eq:mass}
 \sum_{a=1}^{k-1} c_a(X)/u(a)\le 2W(X)/k .
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{1. Number of distinct rounded processing times in one class.}
Fix $a$ and let $q=|V_a|$. The claim holds if $q\le1$. Suppose $q\ge2$ and write the elements of $V_a$ in increasing order as $v_1<\cdots<v_q$.

We first bound the distance from $v_1$ to $v_q$. By the definition of class $a$, every rounded processing time in $V_a$ lies in $(a\Delta,(a+1)\Delta]$. In particular, $v_1>a\Delta$ and $v_q\le(a+1)\Delta$. Subtracting the lower bound for $v_1$ from the upper bound for $v_q$ gives
\[
 v_q-v_1<(a+1)\Delta-a\Delta=\Delta .
\]
We next bound the gap between $v_i$ and $v_{i+1}$. Recall from Step~2 that if $b\le v_i<2b$, the next rounding value after $v_i$ is $v_i+b/k$. This also holds when the next value is the endpoint $2b$. The value $v_{i+1}$ is a rounding value larger than $v_i$, and hence $v_{i+1}-v_i\ge b/k$. The inequality can be strict because some rounding values may occur for no job. To bound $b/k$, use $v_i<2b$, which gives $b>v_i/2$. Also $v_i>a\Delta$, since $v_i\in V_a$. It follows that
\[
 v_{i+1}-v_i\ge b/k>v_i/(2k)>a\Delta/(2k).
\]
There are $q-1$ gaps. Their sum is $v_q-v_1$. By the gap bound, this sum is greater than $(q-1)a\Delta/(2k)$. By the class-width bound, it is less than $\Delta$. Dividing $(q-1)a\Delta/(2k)<\Delta$ by $a\Delta/(2k)$ gives $q-1<2k/a$. In particular, $q\le1+2k/a$.

\emph{2. Number of distinct rounded processing times in the classes indexed by $A_u$.}
Fix $u$. For each $a\in A_u$, the number $u$ is the largest power of two at most $k/a$. This gives two inequalities:
\[
 u\le k/a\qquad\text{and}\qquad k/a<2u .
\]
The second inequality holds because $2u$ is the next power of two after $u$. If $2u\le k/a$, then $u$ would not be the largest such power. We use the two inequalities for different purposes.

First, the left inequality bounds the number of class indices. Multiplying $u\le k/a$ by $a$ gives $au\le k$. Thus $a\le k/u$. Since $a$ is a positive integer, it follows that $A_u\subseteq\{1,\ldots,\lfloor k/u\rfloor\}$, so $|A_u|\le\lfloor k/u\rfloor$.

Second, the right inequality bounds the number of distinct values in each of those classes. Part~1 gives $|V_a|\le1+2k/a$. To substitute $u$ into this bound, multiply $k/a<2u$ by two:
\[
 2k/a=2(k/a)<2(2u)=4u .
\]
Adding one gives $1+2k/a<1+4u$. Consequently
\[
 |V_a|\le1+2k/a<1+4u\le5u ,
\]
where the last inequality uses $u\ge1$.

Finally, sum the per-class bound over the indices in $A_u$. The sets $V_a$ are disjoint because different classes use disjoint intervals $(a\Delta,(a+1)\Delta]$. Hence
\[
 \left|\bigcup_{a\in A_u}V_a\right|=\sum_{a\in A_u}|V_a|
 \le |A_u|\cdot5u\le(k/u)\cdot5u=5k .
\]
The factor $k/u$ bounds how many classes there are. The factor $5u$ bounds how many distinct rounded processing times one such class contains.

\emph{3. Class counts and total scaled processing time.}
For each $a$, the definition of $u(a)$ gives $k/a<2u(a)$. Rearranging yields $1/u(a)<2a/k$. Multiply by $c_a(X)$ and sum over all class indices. This gives
\[
 \sum_a c_a(X)/u(a)\le (2/k)\sum_a a\,c_a(X).
\]
Each job $j\in X\cap J_a$ has $p''_j>a$. Thus the total scaled processing time of the $c_a(X)$ jobs in that class is at least $a\,c_a(X)$. Summing over the classes gives $\sum_a a\,c_a(X)\le\sum_{j\in X}p''_j=W(X)$. Combining the two inequalities proves part~3.
\end{proof}

For later use, the total scaled processing time of all retained jobs is at most $mk$. Indeed, their total rounded processing time is at most $(1+1/k)P$. Dividing by $\Delta$ gives at most $kP/T$, and $P/T\le m$ follows from $T\ge T_0\ge P/m$. This bound holds even when the candidate $T$ is below $\OPT$.

\subsection{The dynamic program over a binary tree}\label{sec:dpoverview}
Fix a candidate makespan $T$. Section~\ref{sec:means} partitions the jobs of each processing-time class into blocks and replaces the processing time of every job in a block by the mean processing time of the jobs in that block. The jobs of one block form a \emph{representative type}. Its multiplicity is the number of jobs in the block.

Consider a binary tree of depth $h=\lceil\log_2 m\rceil$. The root represents all $m$ machines. The two children of each internal node represent disjoint subsets whose union is the set of machines at their parent. A subset may be empty. The algorithm computes one table for each depth $i$. An entry describes a possible assignment at one node at that depth. It specifies the number of machines at the node and, for every processing-time class, the total number of jobs of that class assigned to these machines.

For a representative type of multiplicity $b$, the average number of its jobs per node at depth $i$ is $b/2^i$, since the $2^i$ nodes together contain all $b$ jobs. The table begins to record the individual multiplicity of this type when the average first falls to or below the threshold defined in Section~\ref{sec:table}. At earlier depths, the jobs of this type are included in their class total. At a leaf, all individual multiplicities are recorded.

The algorithm computes the tables from the leaves to the root. At a leaf, it tests whether the specified jobs fit on the specified machines. Corollary~\ref{cor:witness} guarantees a scaled load of at most $k+3$ for a feasible trial, so the leaf test at capacity $k+4$ allows one unit of slack. At an internal node, two accepted child entries can be combined if their numbers of machines, their class totals, and the individual multiplicities recorded at the parent add to the corresponding values in the parent entry. The algorithm accepts $T$ if the root table accepts the entry specifying all $m$ machines, the full number of jobs in each class, and the prescribed multiplicity of every type recorded at the root. Section~\ref{sec:table} gives the precise tests and proves that every $T\ge\OPT$ is accepted. Section~\ref{sec:recover} constructs a schedule of the original jobs from an accepted root entry.

\section{Replacing consecutive processing times by their means}\label{sec:means}
Fix a candidate $T$ and use the scaled processing times $p''_j=p'_j/\Delta$ from Section~\ref{sec:prep}. The dynamic program will distinguish fewer processing times if we give several jobs the same size. We partition jobs into blocks and replace every processing time in a block by the mean over its jobs. This preserves the total processing time of the block. On an individual machine the load may increase, since that machine may have received the smallest jobs of the block.

The algorithm computes the blocks. For the proof, we start from any feasible assignment and show that the jobs obtained by replacement also admit an assignment of small makespan. The algorithm does not need the starting assignment. We first prove two assignment lemmas and then specify the blocks.

\subsection{Integral and fractional assignments with prescribed group counts}
Let $G_1,\ldots,G_D$ be a partition of the jobs into nonempty groups. The index $g$ identifies a group, and $G_g$ is its set of jobs. In the application below, each group consists of jobs in one processing-time class whose processing times have multiplicities in a specified interval. The two assignment lemmas apply to any given partition.

For each machine $i$ and group $G_g$, prescribe a nonnegative integer $c_{ig}$, the number of jobs from $G_g$ that machine $i$ must receive. Thus $\sum_{i=1}^m c_{ig}=|G_g|$. In our application these numbers come from a given assignment in the proof. A \emph{slot} on machine $i$ for group $G_g$ is a position reserved for one job from that group. Machine $i$ has exactly $c_{ig}$ such slots.

\paragraph{The slot ILP and its LP relaxation.}
Write $s_j$ for the processing time used in the assignment under consideration. We will apply the formulation with the scaled processing times $p''_j$ and with the replacement processing times $\bar p_j$. Let $U_i$ be the prescribed upper bound on the load of machine $i$. The integer linear program (ILP) asks for an assignment satisfying
\[
\begin{aligned}
 \sum_{i=1}^m x_{ij}&=1 &&\text{for every job }j,\\
 \sum_{j\in G_g}x_{ij}&=c_{ig} &&\text{for every machine }i\text{ and group }G_g,\\
 \sum_j s_j x_{ij}&\le U_i &&\text{for every machine }i,\\
 x_{ij}&\in\{0,1\} &&\text{for every machine }i\text{ and job }j.
\end{aligned}
\]
Here $x_{ij}=1$ assigns job $j$ to machine $i$. The first two equalities assign every job exactly once and give each machine the prescribed number of jobs from each group. Those jobs can be placed in the corresponding slots in any order. The \emph{slot LP} replaces the binary restrictions by $0\le x_{ij}\le1$. Then $x_{ij}$ is the fraction of job $j$ assigned to machine $i$, and $s_jx_{ij}$ is its contribution to that machine's load. A slot may now receive fractions of several jobs from its group whose fractions sum to one. The prescribed numbers $c_{ig}$ remain integers.

\begin{lemma}[Changing the processing times]\label{lem:prefix}
Suppose an integral assignment of the jobs with processing times $p''_j$ satisfies the prescribed counts $c_{ig}$. Let $W_i$ be the load of machine $i$ in this assignment. Keep the jobs and their group memberships fixed, and give job $j$ a replacement processing time $\bar p_j$.

For each group $G_g$ and each integer $0\le q\le |G_g|$, define
\begin{itemize}
\item $F_g(q)$ as the sum of the $q$ smallest values in the list $(p''_j:j\in G_g)$;
\item $\bar F_g(q)$ as the sum of the $q$ smallest values in the list $(\bar p_j:j\in G_g)$.
\end{itemize}
Both lists count all copies and are sorted independently. Both sums are zero for $q=0$.

Suppose that, for each group $g$, a number $\theta_g\ge0$ satisfies
\begin{equation}\tag{3.1}\label{eq:replacement-smallest}
 \bar F_g(q)\le F_g(q)+q\theta_g
 \qquad\text{for every }q=1,\ldots,|G_g|.
\end{equation}
Then the slot LP for the replacement times $\bar p_j$ has a feasible solution with the same counts $c_{ig}$ and upper bounds
\[
 U_i=W_i+\sum_{g=1}^D c_{ig}\theta_g.
\]
\end{lemma}
\begin{proof}
\emph{Step 1. Specify the load bound for each slot.}
Fix $G_g$ and write $N=|G_g|$. In the given integral assignment put each job of this group in a separate slot reserved for it on its assigned machine. Number these slots $1,\ldots,N$ in nondecreasing order of the old processing time of the job assigned to them, breaking ties arbitrarily. Write $s_r$ for the old processing time in slot $r$ and set $h_r=s_r+\theta_g$. We shall assign fractions of replacement jobs to slot $r$ with total processing time at most $h_r$.

Independently number the jobs of this group $1,\ldots,N$ in nondecreasing order of their replacement processing times $t_1,\ldots,t_N$. Each job occurs once, including when several jobs have the same processing time. By \eqref{eq:replacement-smallest},
\[
 \sum_{j=1}^q t_j\le\sum_{r=1}^q h_r\qquad(1\le q\le N).
\]

\emph{Step 2. State the induction claim.}
For any two nondecreasing lists $t_1,\ldots,t_N$ and $h_1,\ldots,h_N$ satisfying these inequalities, we construct nonnegative assignment variables $y_{rj}$ satisfying
\begin{equation}\tag{3.2}\label{eq:slot-fractions}
 \sum_{j=1}^N y_{rj}=1,\qquad
 \sum_{r=1}^N y_{rj}=1,\qquad
 \sum_{j=1}^N t_j y_{rj}\le h_r .
\end{equation}
The first and third conditions hold for every slot $r$, and the second for every job $j$. Thus row $r$ specifies the fractions assigned to slot $r$, and column $j$ specifies how job $j$ is divided among the slots. We prove the claim by induction on $N$. If $N=1$, take $y_{11}=1$ and use $t_1\le h_1$. For $N>1$, if $h_1\ge t_N$, assign job $r$ to slot $r$ in full. This satisfies the load bound because $t_r\le t_N\le h_1\le h_r$.

\emph{Step 3. Assign fractions to the first slot.}
It remains to consider $t_1\le h_1<t_N$, where $t_1\le h_1$ follows from the hypothesis for $q=1$. Let $d$ be the largest index with $t_d\le h_1$. Then $t_d\le h_1<t_{d+1}$. Define
\[
 \lambda=\frac{h_1-t_d}{t_{d+1}-t_d},\qquad
 y_{1d}=1-\lambda,\qquad y_{1,d+1}=\lambda .
\]
Set all other variables in row $1$ to zero. Since $0\le\lambda<1$, the fractions in this slot are nonnegative and sum to one. Their load is $t_d+\lambda(t_{d+1}-t_d)=h_1$.

There remains a fraction $\lambda$ of job $d$ and a fraction $1-\lambda$ of job $d+1$. Together they have total fraction one. For the induction step regard these two fractions as one temporary job of processing time
\[
 u=\lambda t_d+(1-\lambda)t_{d+1}=t_d+t_{d+1}-h_1 .
\]
As $t_d\le u\le t_{d+1}$, the new sorted list is $t_1,\ldots,t_{d-1},u,t_{d+2},\ldots,t_N$.

\emph{Step 4. Verify the induction hypothesis for slots $2,\ldots,N$.}
Fix $1\le q\le N-1$. If $q<d$, the first $q$ values in the new list are unchanged. Their sum is at most $\sum_{r=1}^q h_r\le\sum_{r=2}^{q+1}h_r$, since $h_r\le h_{r+1}$. If $q\ge d$, the first $q$ values in the new list come from the first $q+1$ old values by replacing $t_d,t_{d+1}$ by $u$. Their sum is therefore
\[
 \sum_{j=1}^{q+1}t_j-(t_d+t_{d+1}-u)
 =\sum_{j=1}^{q+1}t_j-h_1
 \le\sum_{r=2}^{q+1}h_r .
\]
Thus every required inequality holds. The induction hypothesis supplies an assignment of these $N-1$ jobs to the remaining slots.

\emph{Step 5. Recover the variables for the original jobs.}
For each $r=2,\ldots,N$, let $\beta_r$ be the fraction of the temporary job assigned to slot $r$ by the induction hypothesis. Set
\[
 y_{rd}=\lambda\beta_r,\qquad
 y_{r,d+1}=(1-\lambda)\beta_r .
\]
For each other job keep the fraction assigned by induction. In row $r$ the two fractions sum to $\beta_r$ and contribute load $\beta_r u$, so its fraction sum and load are preserved. For the columns, the induction hypothesis gives $\sum_{r=2}^N\beta_r=1$. Including slot $1$, job $d$ has total assigned fraction $(1-\lambda)+\lambda=1$ and job $d+1$ has total fraction $\lambda+(1-\lambda)=1$. All other jobs were assigned in full by induction. This proves \eqref{eq:slot-fractions}.

\emph{Step 6. Sum the fractions on each machine.}
Apply the construction to every group. For job $j$, let $x_{ij}$ be the sum of its fractions in the slots on machine $i$ reserved for its group. The column equalities assign $j$ in full. The row equalities give total fraction $c_{ig}$ from $G_g$ on machine $i$, since this machine has exactly $c_{ig}$ slots for that group. Finally, the old processing times in all slots on $i$ sum to $W_i$. The bound for each of its slots from group $G_g$ exceeds its old processing time by $\theta_g$. Summing the slot load bounds gives $W_i+\sum_g c_{ig}\theta_g=U_i$, as required.
\end{proof}

The comparison of the two sorted lists also follows from the weak-majorization theorem of Marshall, Olkin and Arnold~\cite[Chapter~2, Proposition~D.2]{moa}.

\begin{lemma}[Rounding the slot LP, after Buchem et al.]\label{lem:slots}
Let $G_1,\ldots,G_D$ be the given groups of jobs with rational replacement processing times $\bar p_j$. In each group the largest and smallest processing times differ by at most one. Suppose a rational solution $x$ of the slot LP assigns total fraction $c_{ig}$ of jobs from $G_g$ to machine $i$, where each $c_{ig}$ is a prescribed integer. Write $W_i=\sum_j\bar p_jx_{ij}$ for the fractional load of machine $i$. There is an integral assignment with exactly $c_{ig}$ jobs from $G_g$ on each machine $i$ and load at most $W_i+1$ on that machine. For explicitly listed jobs, such an assignment can be computed in polynomial time.
\end{lemma}
\begin{proof}
\emph{Step 1. Recall the rounding result.}
Lemma~11 in the full version of Buchem, Rohwedder, Vredeveld and Wiese~\cite{brvw} rounds a feasible fractional assignment with prescribed integer numbers of jobs from each processing-time interval on each machine. For maximum processing time $p_{\max}$, their intervals have the form $((g-1)\eta p_{\max},g\eta p_{\max}]$. If the fractional load on machine $i$ lies in its prescribed interval $[L_i,U_i]$, their algorithm preserves its counts and gives integral load in $[L_i-\eta p_{\max},U_i+\eta p_{\max}]$. We apply this result after shifting the processing times to put each of our groups into its own interval.

\emph{Step 2. Put each group in a separate interval.}
First consider the case used below. Each group has span strictly smaller than one. In particular, if $G_g=G_{a,b}$, all its replacement times are block means in $(a,a+1]$. Fix a group $G_g$ and put $M_g=\max_{j\in G_g}\bar p_j$. In the application, $M_g\le a+1$ and $\bar p_j>a$ for every $j\in G_g$, so $0\le M_g-\bar p_j<1$. The same inequality holds for any group of span strictly smaller than one.

Give every job $j\in G_g$ shifted processing time $\bar p_j+g-M_g=g-(M_g-\bar p_j)$. This lies in $(g-1,g]$, and a job attaining $M_g$ has shifted time exactly $g$. Thus the $D$ nonempty groups occupy the $D$ required intervals, $p_{\max}=D$, and $\eta=1/D$ gives interval width one.

\emph{Step 3. Apply the rounding result and undo the shift.}
For machine $i$, the change in fractional load is
\[
 H_i=\sum_{g=1}^D(g-M_g)\sum_{j\in G_g}x_{ij}
     =\sum_{g=1}^D(g-M_g)c_{ig}.
\]
Set $L_i=U_i=W_i+H_i$. The shifted fractional assignment satisfies these targets with equality and has the prescribed integer counts. Step~1 yields an integral assignment of shifted load at most $W_i+H_i+1$. It assigns exactly $c_{ig}$ jobs of group $G_g$ to machine $i$. Therefore the change in its integral load under the shift is also $H_i$. Subtracting $H_i$ proves the upper bound $W_i+1$.

\emph{Step 4. Include groups of span exactly one.}
Take a common positive integer denominator $Q$ for the processing times and the fractional loads $W_i$. Set $w=1+1/(2Q)$. In group $G_g$, add $gw-M_g$ to every processing time. Its maximum shifted time is $gw$ and its minimum is at least $gw-1>(g-1)w$. Thus Step~1 applies with $p_{\max}=Dw$, $\eta=1/D$ and interval width $w$. Repeating Step~3 with the new shifts gives integral load at most $W_i+1+1/(2Q)$. Every integral load and $W_i$ are multiples of $1/Q$. An integral load strictly greater than $W_i+1$ would therefore be at least $W_i+1+1/Q$, exceeding this bound. This proves the claimed upper bound in all cases. Taking the product of the input denominators for the times and the computed loads gives a suitable $Q$ of polynomial encoding length. The shifts and the cited rounding algorithm thus take polynomial time. Appendix~\ref{sec:pivot} gives an integer implementation for the application in Section~\ref{sec:recover}.
\end{proof}

\subsection{Choosing the representative processing times}

Fix a candidate makespan $T$. Recall that $p'_j$ is the rounded processing time of job $j$, and $p''_j=p'_j/\Delta$ is its scaled processing time for this candidate. All processing times in this subsection are measured in these scaled units.

\paragraph{Processing-time classes.}
For $a=1,\ldots,k-1$, recall that
\[
 J_a=\{j\text{ retained}:a<p''_j\le a+1\}.
\]
Thus $J_a$ is a set of jobs. Its set of distinct scaled processing times is
$\{p''_j:j\in J_a\}\subseteq(a,a+1]$.
Let $u(a)$ be the largest power of two at most $k/a$. For each power of two $u$, let
\[
 A_u=\{a\in\{1,\ldots,k-1\}:u(a)=u\}.
\]
Thus $a\in A_u$ means that the class $J_a$ has parameter $u(a)=u$.

\paragraph{Partitioning one class according to multiplicity.}
Fix a class $J_a$ and write $u=u(a)$. For each distinct scaled processing time $x$ occurring in $J_a$, define its multiplicity by
\[
 v(x)=|\{j\in J_a:p''_j=x\}|.
\]
Set $B_u=(2u)^8$. For each integer $b\ge0$, define
\begin{equation}\tag{2}\label{eq:band}
 G_{a,b}=\{j\in J_a:B_u^b\le v(p''_j)<B_u^{b+1}\}.
\end{equation}
Both $J_a$ and $G_{a,b}$ are sets of jobs. The index $a$ specifies the interval $(a,a+1]$ containing their scaled processing times. The index $b$ specifies the interval $[B_u^b,B_u^{b+1})$ containing their multiplicities. More explicitly, if $x$ occurs seven times in $J_a$, we use $v(x)=7$ to choose $b$, and all seven jobs of size $x$ belong to $G_{a,b}$. In general, every positive multiplicity belongs to exactly one of these intervals, so the nonempty groups $G_{a,b}$ partition $J_a$.

\paragraph{Blocks within one group.}
Fix a nonempty group $G_{a,b}$. List the distinct scaled processing times of its jobs in strictly increasing order as $x_1<x_2<\cdots<x_s$. Write $w_i=v(x_i)$, so that exactly $w_i$ jobs of this group have processing time $x_i$.

A \emph{block} consists of consecutive values $x_\ell,x_{\ell+1},\ldots,x_r$ in this list, together with all jobs having any of these values. Here $1\le\ell\le r\le s$. Consecutiveness is with respect to the list for the particular group $G_{a,b}$. A value from another multiplicity group plays no role in this ordering.

For a block $C$ containing the values $x_\ell,\ldots,x_r$, set
\[
 n_C=\sum_{i=\ell}^r w_i,\qquad
 \mu_C=\frac{\sum_{i=\ell}^r w_ix_i}{n_C}.
\]
The block contains $n_C$ jobs. We give each of them the replacement processing time $\bar p_j=\mu_C$. These jobs form one \emph{representative type}, of processing time $\mu_C$ and multiplicity $n_C$.

The following lemma specifies how to choose the blocks. Its approximation guarantee concerns one group $G_{a,b}$ at a time. Only its last assertion counts representative types across several classes.

\begin{lemma}[Number of representatives and sums of the smallest jobs]\label{lem:compress}
Every nonempty group $G_{a,b}$ with $u=u(a)$ can be partitioned into $O(\sqrt{u\log(2u)})$ blocks with the following properties.
\begin{enumerate}
\item For $0\le q\le |G_{a,b}|$, let $F(q)$ be the sum of the $q$ smallest scaled processing times in this group and $\bar F(q)$ the sum of the $q$ smallest replacement processing times. Each list has one entry for each job and is sorted independently. Both sums are zero for $q=0$. For every such integer $q$,
\[
 0\le \bar F(q)-F(q)\le q/u.
\]
\item Every block $C$ has multiplicity $B_u^b\le n_C<5uB_u^{b+1}$.
\item For each fixed power of two $u$, the classes indexed by $A_u$ together give at most $5k$ representative types.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Step 1. Bound the number of jobs in one group.}
Fix $G_{a,b}$ and put $B=B_u^b$ and $N=\sum_{i=1}^s w_i$. By \eqref{eq:band}, $B\le w_i<BB_u$ for every $i$. Part~2 of Lemma~\ref{lem:classes} bounds the number of distinct rounded times in $J_a$ by $5u$. Division by $\Delta>0$ preserves distinctness, so the group contains at most $s\le5u$ distinct scaled times. Consequently $N\ge B$ and $N<sBB_u\le5uBB_u$. It follows that
\[
 1\le N/B<5uB_u,\qquad
 J:=1+\lceil\log_2(N/B)\rceil=O(\log(2u)),
\]
where the last estimate uses $B_u=(2u)^8$.

\emph{Step 2. Choose the parameters.}
If $J\ge u$, place each distinct value, together with all its copies, in its own block. Each job keeps its processing time, and the number of blocks is $s\le5u\le5\sqrt{uJ}$. This case can occur only for small $u$. Indeed, writing $u=2^d$ gives $J\le12+9d<2^d$ for $d\ge7$ (the last inequality holds at $d=7$ and persists when $d$ increases by one).

Suppose now that $J<u$. Let $h$ be the smallest nonnegative integer for which $(2^{-h})^2\le J/u$. Set $\gamma=2^{-h}$ and $\alpha=1/(u\gamma)$. By the choice of $h$,
\[
 \tfrac12\sqrt{J/u}<\gamma\le\sqrt{J/u}<1,\qquad \alpha\gamma=1/u .
\]

\emph{Step 3. Construct the blocks.}
For $1\le i\le s$, let $z_i=\sum_{d<i}w_d$ be the number of jobs in this group whose processing time is strictly smaller than $x_i$. Place $x_1$ and all its copies in a separate block. For each $i\ge2$, we have $B\le w_1\le z_i<N$. Define $r_i,t_i$ as the unique nonnegative integers satisfying
\[
 B(1+\gamma)^{r_i}\le z_i<B(1+\gamma)^{r_i+1},\qquad
 a+t_i\alpha<x_i\le a+(t_i+1)\alpha.
\]
Place values with the same pair $(r_i,t_i)$ in one block. Both indices are nondecreasing as $i$ increases, since both $z_i$ and $x_i$ increase. Thus the values with a given pair occur consecutively.

\emph{Step 4. Count the blocks in this group.}
If $s=1$, there is just one block. Otherwise, $r_i<\log_2(N/B)/\log_2(1+\gamma)$. Since $0<\gamma<1$, concavity of $\log_2(1+x)$ between $0$ and $1$ gives $\log_2(1+\gamma)\ge\gamma$. Thus there are $O(1+J/\gamma)$ possible first indices. Since $a+t_i\alpha<x_i\le a+1$, there are at most $\lceil1/\alpha\rceil$ possible second indices. After the first pair, each new pair requires a strict increase in at least one index. Each index can increase fewer times than its number of possible values. Including the separate block for $x_1$, the number of blocks is therefore $O(1+J/\gamma+1/\alpha)$. Step~2 gives $J/\gamma<2\sqrt{uJ}$ and $1/\alpha=u\gamma\le\sqrt{uJ}$. In both cases of Step~2, the number of blocks is $O(\sqrt{uJ})=O(\sqrt{u\log(2u)})$.

\emph{Step 5. Bound the change in the sum of the $q$ smallest times.}
For $q=0$ both sums are zero. Fix $1\le q\le N$. Order the jobs of the group by nondecreasing scaled processing time. Each block occupies consecutive positions in this list. Its weighted mean lies between its smallest and largest values because all weights are positive. Since the largest value in one block is strictly smaller than the smallest value in the next, replacement by the means preserves the order of the blocks.

Let $C$ be the block containing position $q$, and let $x_\ell,\ldots,x_r$ be its distinct values. The first $z_\ell$ positions belong to complete blocks preceding $C$. Each such block $D$ contributes the same sum before and after replacement, by the definition of $n_D\mu_D$. Put $m=q-z_\ell$, so $1\le m\le n_C$. Write $y_1\le\cdots\le y_{n_C}$ for the processing times in $C$ before replacement, with $w_i$ copies of $x_i$ for each $\ell\le i\le r$. The first $m$ jobs in $C$ contribute $\sum_{h=1}^m y_h$ before replacement and $m\mu_C$ afterwards. Cancelling the complete blocks gives
\[
 \bar F(q)-F(q)=m\mu_C-\sum_{h=1}^m y_h
 =\sum_{h=1}^m(\mu_C-y_h).
\]
For the lower bound, use $n_C\mu_C=\sum_{d=1}^{n_C}y_d$. Multiplying the difference by $n_C$ and cancelling the terms with both indices at most $m$ gives
\[
 n_C\left(m\mu_C-\sum_{h=1}^m y_h\right)
 =\sum_{h=1}^m\sum_{d=m+1}^{n_C}(y_d-y_h)\ge0.
\]
Every summand is nonnegative because $d>m\ge h$.

For the upper bound, a block with just one distinct value gives zero change. Otherwise $C$ is a block constructed from an index pair in Step~3. We use the processing-time interval for this pair to bound the increase of one job. Its endpoints give
\[
 a+t_\ell\alpha<x_\ell\le x_r\le a+(t_\ell+1)\alpha,
 \qquad x_r-x_\ell<\alpha .
\]
Recall that $x_r$ is the largest processing time in $C$. Subtracting $x_r$ from the formula for the weighted mean gives
\[
 \mu_C-x_r
 =\frac{1}{n_C}\sum_{i=\ell}^r w_i(x_i-x_r)\le0,
\]
since $x_i\le x_r$ and $w_i>0$ for every index in the sum. Also $y_h\ge x_\ell$ for every $h$, because each $y_h$ is one of $x_\ell,\ldots,x_r$ and $x_\ell$ is the smallest of these values. It follows that
\[
 \mu_C-y_h\le x_r-y_h\le x_r-x_\ell<\alpha .
\]
If $y_h=x_r$, the preceding formula for $\mu_C-x_r$ gives the stronger upper bound zero.

It remains to count how many jobs can contribute a positive term. Only jobs with $y_h<x_r$ can do so. Their number in the entire block is $\sum_{i=\ell}^{r-1}w_i=z_r-z_\ell$, so at most this many occur among its first $m$ jobs. To bound this number, use the other interval defining the pair in Step~3. With $L=B(1+\gamma)^{r_\ell}$, both $z_\ell$ and $z_r$ belong to $[L,(1+\gamma)L)$. Hence $z_r<(1+\gamma)L\le(1+\gamma)z_\ell$, which gives $z_r-z_\ell\le\gamma z_\ell$. Combining the bound on the number of positive terms with the bound on each term gives
\[
 \bar F(q)-F(q)\le (z_r-z_\ell)\alpha
 \le \gamma z_\ell\alpha=z_\ell/u\le q/u .
\]
Here $\alpha\gamma=1/u$ by Step~2, and $z_\ell<q$ because position $q$ is in $C$.

\emph{Step 6. Bound the multiplicities and count the types across classes.}
A block contains at least one distinct value, and each of its values has at least $B_u^b$ copies. Thus $n_C\ge B_u^b$. It contains at most $5u$ distinct values, each with fewer than $B_u^{b+1}$ copies. Summing these multiplicities gives $n_C<5uB_u^{b+1}$.

Fix a power of two $u$. Each block $D$ in a group $G_{a,b}$ with $a\in A_u$ contributes one representative type, with processing time $\mu_D$ and multiplicity $n_D$. To bound the number of these types, consider the smallest original scaled processing time $p''_j$ in each block. Two different blocks have different smallest values. Indeed, each scaled processing time $x$ belongs to a unique class interval $(a,a+1]$. Its multiplicity $v(x)$ determines a unique group $G_{a,b}$, and all copies of $x$ belong to a single block of that group. Thus the number of blocks is at most the number of distinct scaled processing times in $\bigcup_{a\in A_u}J_a$. By Lemma~\ref{lem:classes}, part~2, this number is at most $5k$, since scaling by $1/\Delta$ preserves distinctness. Hence these classes give at most $5k$ representative types.
\end{proof}

\subsection{Load of the representative jobs}
Fix a candidate makespan $T$. Recall that $p''_j=p'_j/\Delta$ is the scaled processing time of retained job $j$. The class $J_a$ contains the retained jobs with $a<p''_j\le a+1$. Within $J_a$, the groups $G_{a,b}$ partition the jobs according to the multiplicity of their scaled processing time. Lemma~\ref{lem:compress} partitions each nonempty group into blocks. If job $j$ belongs to block $C$, its replacement processing time is the weighted mean $\bar p_j=\mu_C$. Thus a block containing $n_C$ jobs gives exactly $n_C$ representative jobs of processing time $\mu_C$.

\begin{corollary}[Feasibility after replacement]\label{cor:witness}
Suppose the original jobs admit a schedule of makespan at most $T$ on the $m$ identical machines. Then the representative jobs admit an integral assignment to these machines such that
\[
 \sum_{j\text{ assigned to machine }i}\bar p_j\le k+3
 \qquad\text{for every }i=1,\ldots,m.
\]
More precisely, fix any original schedule of makespan at most $T$, and let $X_i$ be the set of retained jobs on machine $i$ in that schedule. The integral assignment of the representative jobs can be chosen so that machine $i$ receives exactly $|X_i\cap G_{a,b}|$ jobs from each group $G_{a,b}$. In particular, the representative jobs fit at the scaled capacity $k+4$ used by the dynamic program.
\end{corollary}
\begin{proof}
\emph{Step 1. Bound the scaled load before replacement.}
Fix an original schedule of makespan at most $T$. If no jobs are retained, every machine has load zero and the claim follows. Otherwise, consider machine $i$. The jobs in $X_i$ form a subset of the original jobs on this machine, so
\[
 \sum_{j\in X_i}p_j\le T.
\]
The rounding in Section~\ref{sec:prep} gives $p'_j\le(1+1/k)p_j$ for each retained job. Summing this inequality over $X_i$ gives
\[
 \sum_{j\in X_i}p'_j\le (1+1/k)T.
\]
Recall that $\Delta=(1+1/k)T/k$. Dividing the preceding inequality by $\Delta$, we obtain the bound on the scaled load of machine $i$,
\[
 W(X_i):=\sum_{j\in X_i}p''_j
 =\frac{1}{\Delta}\sum_{j\in X_i}p'_j
 \le\frac{(1+1/k)T}{\Delta}=k.
\]

\emph{Step 2. Apply Lemma~\ref{lem:prefix} with the counts from the given schedule.}
For each nonempty group $G_{a,b}$, prescribe the integer
\[
 c_{i,(a,b)}:=|X_i\cap G_{a,b}|.
\]
This is the number of jobs from $G_{a,b}$ on machine $i$ before replacement. Each job of the group belongs to exactly one set $X_i$. Hence $\sum_{i=1}^m c_{i,(a,b)}=|G_{a,b}|$, and the assignment from Step~1 satisfies all the prescribed counts.

To check the processing-time hypothesis of Lemma~\ref{lem:prefix}, fix one group $G_g=G_{a,b}$. Here $g$ denotes the pair $(a,b)$. For $0\le q\le |G_g|$, let $F_g(q)$ be the sum of the $q$ smallest scaled times $p''_j$ in this group, and let $\bar F_g(q)$ be the sum of its $q$ smallest replacement times $\bar p_j$. Each job contributes one entry to each list. By Lemma~\ref{lem:compress},
\[
 \bar F_g(q)\le F_g(q)+\frac{q}{u(a)},
\]
where $u(a)$ is the largest power of two at most $k/a$. This is precisely the hypothesis of Lemma~\ref{lem:prefix} with $\theta_g=1/u(a)$.

Lemma~\ref{lem:prefix} therefore gives a fractional assignment of the representative jobs. On machine $i$, it assigns total fraction $c_{i,(a,b)}$ from each group $G_{a,b}$, and its load is at most
\[
 W(X_i)+\sum_{(a,b):\,G_{a,b}\ne\varnothing}\frac{c_{i,(a,b)}}{u(a)}.
\]

\emph{Step 3. Bound the increase in fractional load by two.}
For a fixed class $J_a$, the denominator $u(a)$ is the same for every multiplicity group $G_{a,b}$. Moreover, those groups partition $J_a$. Consequently,
\[
 \sum_{b:\,G_{a,b}\ne\varnothing}c_{i,(a,b)}
 =|X_i\cap J_a|=c_a(X_i).
\]
Here $c_a(X_i)$ counts all jobs of class $J_a$ assigned to machine $i$ in the original schedule. We may therefore write the increase allowed in Step~2 as
\[
 \sum_{(a,b):\,G_{a,b}\ne\varnothing}\frac{c_{i,(a,b)}}{u(a)}
 =\sum_{a=1}^{k-1}\frac{c_a(X_i)}{u(a)}.
\]
Part~3 of Lemma~\ref{lem:classes} applies to every subset of retained jobs. Applied to $X_i$, it gives
\[
 \sum_{a=1}^{k-1}\frac{c_a(X_i)}{u(a)}
 \le\frac{2W(X_i)}{k}\le2,
\]
where the last inequality uses $W(X_i)\le k$ from Step~1. Thus the fractional load on machine $i$ after replacement is at most $W(X_i)+2\le k+2$.

\emph{Step 4. Assign whole representative jobs.}
We verify the remaining hypothesis of Lemma~\ref{lem:slots}. Fix a group $G_{a,b}$. Every scaled processing time used to form one of its block means belongs to $(a,a+1]$. A weighted mean with positive weights is at least the smallest value and at most the largest. It follows that every replacement time in this group also belongs to $(a,a+1]$. In particular,
\[
 \max_{j\in G_{a,b}}\bar p_j-\min_{j\in G_{a,b}}\bar p_j<1.
\]
The replacement times are rational because they are means of rational scaled times with integer multiplicities. The fractional assignment constructed in Lemma~\ref{lem:prefix} is rational as well.

We can now apply Lemma~\ref{lem:slots} to the fractional assignment from Step~2. It gives an integral assignment preserving every count $c_{i,(a,b)}$ and increasing the load on each machine by at most one scaled unit. By Step~3, the resulting load on every machine is at most $(k+2)+1=k+3$.
\end{proof}

\section{The dynamic program}\label{sec:table}
Fix a candidate makespan $T$. Corollary~\ref{cor:witness} shows that if the original jobs fit on $m$ machines by time $T$, then the representative jobs fit on these machines with scaled load at most $k+3$. The dynamic program uses scaled capacity $k+4$ on each machine.

Each block $C$ from Section~\ref{sec:means} gives one representative type. Index the types by $j$. If type $j$ comes from block $C$ in class $J_a$, write $b_j=n_C$ for its number of jobs, $w_j=\mu_C$ for their common scaled processing time, and $a(j)=a$ for their class index. Thus $b_j$ is the multiplicity denoted by $B_r$ for type $r$ in Section~\ref{sec:dpoverview}. Different blocks retain their own type indices even if their means coincide. The total number of jobs of class $a$ is
\[
 N_a=|J_a|=\sum_{j:\,a(j)=a}b_j.
\]
A \emph{configuration} is a multiset of representative jobs whose total scaled processing time is at most $k+4$. It describes the jobs assigned to one machine. The empty configuration is allowed.

\paragraph{Meaning of a table entry.}
Recall the binary tree from Section~\ref{sec:dpoverview}. Its root represents all $m$ machines. At each internal node the two children represent disjoint collections of machines whose union is the collection at their parent. A collection may be empty. The leaves have depth $h=\lceil\log_2m\rceil$. For $m=1$ the root is itself a leaf.

There is one table for each depth $i$. An entry proposes counts for \emph{one} of the $2^i$ collections at that depth. To specify which counts it contains, recall that $u(a)$ is the largest power of two at most $k/a$. Write
\[
 R_i=\{j:b_j/2^i\le256u(a(j))^2\}.
\]
In a division of a schedule containing all $b_j$ jobs of type $j$, the counts of that type in the $2^i$ collections sum to $b_j$. Thus $b_j/2^i$ is their average. This average determines whether the entry records a separate count for type $j$.

The entry is indexed by the nonnegative integers
\[
 \bigl(z,(z_a)_{1\le a\le k-1},(y_j)_{j\in R_i}\bigr).
\]
Here $z$ is the proposed number of machines in the collection. For every class $a$, $z_a$ is the proposed number of jobs of that class assigned to these machines, counting every type in the class. For each $j\in R_i$, $y_j$ is the proposed number of jobs of that particular type assigned to the same machines.

Suppose that $j$ belongs to class $a$ and $b_j/2^i>256u(a)^2$. Then $j\notin R_i$. Its jobs contribute to $z_a$, and the entry leaves open how many of those $z_a$ jobs have type $j$. In any assignment realizing the entry, the difference
\[
 z_a-\sum_{\substack{j\in R_i\\a(j)=a}}y_j
\]
is the combined number of jobs in this collection from all omitted types of class $a$. For example, if exactly two types of the class are omitted, the difference specifies the sum of their two counts. If all types of the class are recorded, the difference must be zero.

Moving down the tree, the average $b_j/2^i$ halves at every division. At the first depth $t$ for which $b_j/2^t\le256u(a)^2$, each collection specifies an individual count for type $j$. Every descendant continues to specify this count. At a leaf, all individual type counts are available, and the algorithm tests whether the specified jobs fit on the specified machines. Section~\ref{sec:recover} explains how to recover the prescribed jobs if the selected leaf assignments contain a different total number of positions for an omitted type than its given multiplicity $b_j$.

The algorithm computes the tables from the leaves towards the root. At an internal node it combines two accepted child entries. The counts in the children must add to the proposed machine count, every class total, and every individual type count recorded at the parent.

\paragraph{Ranges of the recorded counts.}
For each power of two $u$, call the classes with $u(a)=u$ the \emph{size group} $u$. In size group $u$, define $M_u=256u^2$ and $s_u=(2u)^{-3}$. At depth $i$, classify a type $j$ in this size group by its average count $v_j(i)=b_j/2^i$.
\begin{equation}\tag{3}\label{eq:thresholds}
\begin{array}{ll}
 v_j(i)>M_u & \text{include its jobs in the class total only},\\
 s_u\le v_j(i)\le M_u & \text{record its individual count }y_j,\\
 v_j(i)<s_u & \text{record }y_j\text{ and include it in the sum over rare types of size group }u.
\end{array}
\end{equation}
The first line is precisely the case $j\notin R_i$ described above. In both the second and third lines, $j\in R_i$, and the jobs of type $j$ also contribute to their class total. A type in the third line is called \emph{rare at depth $i$}. Even when $v_j(i)<1$, its proposed count $y_j$ is an integer. The number $v_j(i)$ is an average over all $2^i$ collections, whereas $y_j$ counts whole jobs in one collection.

At depth $h$ every type count is recorded. To prove this, let $P$ be the total original processing time. By the choice of $T_0$ and $T$, $P\le mT_0\le mT$. Rounding increases the processing time of each retained job by a factor of at most $1+1/k$. Dividing by $\Delta=(1+1/k)T/k$, we find that the total scaled processing time of the retained jobs is at most
\[
 \frac{(1+1/k)mT}{\Delta}=mk.
\]
Replacement by block means preserves the total processing time in every block. Thus all representative jobs together also have scaled processing time at most $mk$.

The $b_j$ representatives of type $j$ contribute $b_jw_j$ to this total. Since $w_j\in(a(j),a(j)+1]$, we obtain $a(j)b_j<b_jw_j\le mk$. Now $2^h\ge m$, so $b_j/2^h\le b_j/m$. The preceding bound gives $b_j/m\le k/a(j)$. Finally, $u=u(a(j))$ is the largest power of two at most $k/a(j)$, so the next power of two satisfies $k/a(j)<2u$. Combining these inequalities gives
\[
 v_j(h)=\frac{b_j}{2^h}\le\frac{b_j}{m}\le\frac{k}{a(j)}<2u\le M_u.
\]
Hence $j\in R_h$. This argument applies to every candidate $T$ tested by the algorithm.

\paragraph{Example.}
Choose $\varepsilon=13/64$, so $k=64$. Take $m=8192$ machines, one job of size $1$, one job of size $992/4096$, and $6400$ copies each of $1056/4096$ and $1088/4096$. The sizes are expressed in units of the longest job. Multiplying them all by $4096$ gives the integer processing times $4096,992,1056,1088$, with the same multiplicities and the same scaled times. For $k=64$, Corollary~\ref{cor:witness} gives the scaled load bound $k+3=67$, and the dynamic program permits scaled load $k+4=68$ per machine.

In the stated units, the longest job has size one and the total work is less than $m$, so $T_0=1$. Since $992/4096>13/64=\varepsilon T_0$, every job is retained. At the first trial $T=1$, all four sizes are already rounding values from Step~2 of Section~\ref{sec:prep}, and $\Delta=65/4096$. The two frequent sizes become $1056/65$ and $1088/65$. Both belong to $(16,17]$, so their class index is $a=16$. The single job of scaled size $992/65$ belongs to class $15$. Both classes have $u=4$, $M_u=4096$, and $s_u=1/512$.

In class $J_{16}$, exactly $6400$ jobs have scaled processing time $1056/65$, and exactly $6400$ have scaled processing time $1088/65$. Here $u(16)=4$ and $B_4=8^8$. Since $B_4^0=1\le6400<B_4^1$, all $12800$ jobs belong to the multiplicity group $G_{16,0}$. In Lemma~\ref{lem:compress}, $B=B_u^0=1$, $N=12800$, and $J=1+\lceil\log_2(N/B)\rceil=15\ge u$. Step~2 therefore puts each distinct size and all its copies in a separate block. The two block means are $1056/65$ and $1088/65$.

The job of original size $1$ is also retained. Its scaled time is $1/\Delta=4096/65\in(63,64]$. It is the only job of class $63$ and forms a representative type of multiplicity one. For this class $u(63)=1$, so $M_1=256$ and $s_1=1/8$. Its count is recorded from the root. It becomes rare at depth four, where its average is $1/16<1/8$.

The following table shows one frequent representative from class $16$ and the representative with multiplicity one from class $15$. Each displayed number is the average $v_j(i)$ used in \eqref{eq:thresholds}.
\begin{center}
\begin{tabular}{@{}rllll@{}}\toprule
Depth $i$ & \multicolumn{2}{c}{Type with $6400$ jobs} & \multicolumn{2}{c}{Class-$15$ type with one job}\\
 & Average & Individual count & Average & Individual count\\
\midrule
$0$ & $6400$ & omitted & $1$ & recorded\\
$1$ & $3200$ & recorded & $1/2$ & recorded\\
$9$ & $12.5$ & recorded & $1/512$ & recorded\\
$10$ & $6.25$ & recorded & $1/1024$ & recorded, rare\\
\bottomrule\end{tabular}
\end{center}
At the root, $v_j(0)=6400>4096=M_u$ for each frequent type. The root therefore specifies their common class total $z_{16}=12800$ and omits the two individual counts. At depth one, the average for either type is $3200\le4096$. Both children of the root therefore specify an integer count for each frequent type.

Consider one of these types $j$, and denote its counts in the two children by $y_j^1$ and $y_j^2$. From depth one downwards, every division preserves its individual count. Consequently, the total number $b'_j$ of positions labeled $j$ in the selected leaf assignments is $b'_j=y_j^1+y_j^2$. This sum can differ from $6400$, because the root requires only the combined total $12800$ for the two types. Section~\ref{sec:recover} uses this example again to show how the prescribed multiplicities are restored.

For the type with one job in class $15$, we have $s_u=1/512\le v_j(0)=1\le4096=M_u$, so the root records its count. At depth nine its average $1/512$ equals $s_u$ and still satisfies the second line of \eqref{eq:thresholds}. At depth ten its average $1/1024$ is strictly smaller than $s_u$. The entry continues to record its individual count and now includes that count in the sum over rare types.

\paragraph{Specification of the entries.}
We can now specify the entries of the table. The bounds below limit how far a count for one collection of machines can differ from its global multiplicity divided by $2^i$. Section~\ref{sec:balancediv} proves that every feasible representative schedule admits a division satisfying these bounds.

Fix $H=12$. Each table entry at depth $i$ specifies the following nonnegative integers.
\begin{itemize}
\item A machine count $z$ with $|z-m/2^i|\le2H$.
\item For every class $a$, a count $z_a$ with $|z_a-N_a/2^i|\le2Hu(a)$.
\item For every recorded type $j$, a count $y_j$ with $|y_j-b_j/2^i|\le2Hu(a(j))$.
\end{itemize}
In addition, for each size group $u$, require
\[
 \sum_{\substack{j:\,u(a(j))=u\\v_j(i)<s_u}}y_j\le5ks_u+4Hu.
\]
Empty classes and size groups may be ignored. At the root require $z=m$, $z_a=N_a$ for every class $a$, and $y_j=b_j$ for every recorded type $j$.

For example, the allowed values of $z_a$ are the integers from
\[
 \max\{0,\lceil N_a/2^i-2Hu(a)\rceil\}
 \quad\text{to}\quad \lfloor N_a/2^i+2Hu(a)\rfloor.
\]
There are at most $4Hu(a)+1$ choices. The same calculation gives at most $4Hu(a(j))+1$ choices for $y_j$. Since $j\in R_i$, its average is at most $M_u$, and hence $y_j\le M_u+2Hu$ for $u=u(a(j))$. The machine count has at most $4H+1$ choices.

There are at most $k-1$ classes in total. By Lemma~\ref{lem:classes}, at most $\lfloor k/u\rfloor$ of them belong to size group $u$. By Lemma~\ref{lem:compress}, those classes together contain at most $5k$ representative types. Since $u$ ranges over powers of two at most $k$, at most $5k(1+\lfloor\log_2 k\rfloor)$ individual type counts can be recorded at one depth. Section~\ref{sec:count} uses the sum bound for rare types to count the admissible vectors jointly and obtains $2^{O(k)}$ entries per depth.

The tolerances come from the discrepancy argument in Section~\ref{sec:balancediv}. As in the recursive division used by Jansen and Rohwedder~\cite{jr}, the machines are divided into two parts while several counts are kept close to half their parent values. For a class or type in size group $u$, we apply the division lemma to the job count divided by $u$. Its deviation from the corresponding average is at most $2H$ at every depth. Multiplication by $u$ gives the tolerance $2Hu$ for the integer job count. The machine count is measured in units of one and therefore has tolerance $2H$. Lemma~\ref{lem:rare} proves the separate bound $5ks_u+4Hu$ for rare jobs.

\paragraph{Leaf entries.}
At a leaf, all type counts are available, as proved above. First check
\[
 z_a=\sum_{j:\,a(j)=a}y_j\qquad\text{for every class }a.
\]
If one equality fails, reject the entry. Otherwise the proposed multiset consists of exactly $y_j$ jobs of each type $j$. Test whether these jobs can be assigned to $z$ machines of capacity $k+4$.

There are at most $25$ machines in this test. Indeed, $2^h\ge m$, so $m/2^h\le1$. The machine-count bound gives $z\le m/2^h+2H\le1+2H=25$. For $z=0$, accept exactly when all job counts are zero. For $z>0$, let $q=\sum_j y_j$. Every retained job has scaled time in an interval $(a,a+1]$ with $a\ge1$. Its time is strictly greater than one because the lower endpoint is excluded. The same holds for a representative, since it is a weighted mean of times from one such interval. The total available capacity is $z(k+4)$, so reject if $q>z(k+4)$.

For a remaining entry, enumerate all assignments of the $q$ jobs to the $z$ labeled machines. Accept if one assignment has load at most $k+4$ on each machine, and store one such assignment. Each job has $z$ choices of machine, and $q\le25(k+4)$. Thus there are at most $z^q\le25^{25(k+4)}=2^{O(k)}$ assignments. Computing their loads takes $O(q+z)$ operations per assignment. Including the checks on the class and type counts, the leaf test takes $2^{O(k)}$ arithmetic operations per entry.

\paragraph{Internal entries and the root.}
After computing the leaf table, process depths $i=h-1,\ldots,0$. Fix a proposed entry at depth $i$. Look for two accepted entries from depth $i+1$, using superscripts $1$ and $2$ for their counts. Accept the proposed parent entry exactly when some pair satisfies
\[
\begin{aligned}
 z^1+z^2&=z,\\
 z_a^1+z_a^2&=z_a &&\text{for every class }a,\\
 y_j^1+y_j^2&=y_j &&\text{for every }j\in R_i .
\end{aligned}
\]
Store the indices of one such pair. The first equality adds the numbers of machines in two disjoint collections. The second adds the numbers of jobs of each class on those machines. The third adds the numbers of jobs of every type for which the parent specifies an individual count.

Since $R_i\subseteq R_{i+1}$, each type recorded at the parent has a coordinate in both children. For $j\in R_{i+1}\setminus R_i$, the two children have coordinates $y_j^1,y_j^2$, but the parent has no coordinate $y_j$. These jobs enter the second equality through their class $a(j)$. When computing the tables upwards, the algorithm drops a type coordinate at precisely the depth prescribed by \eqref{eq:thresholds}. This depth depends only on $b_j$ and $u(a(j))$ and is determined before a pair of child entries is chosen.

All nodes at depth $i+1$ have the same allowed entries and the same acceptance test. The algorithm therefore computes one table for that depth. Either child may use any accepted entry in this table. The same entry may be used for both children when their two disjoint collections have the same counts. The algorithm accepts $T$ if the required root entry is accepted.

\subsection{Every feasible trial is accepted}\label{sec:balancediv}
Fix a candidate makespan $T$, and suppose that the original jobs admit a schedule of makespan at most $T$. By Corollary~\ref{cor:witness}, there is an assignment of all representative jobs to the $m$ machines with scaled load at most $k+3$ on each machine. Fix such an assignment.

We divide its machines recursively into two collections until we reach depth $h=\lceil\log_2m\rceil$. Each machine keeps all jobs assigned to it. We will choose the divisions so that, at every node, the numbers of machines and jobs satisfy the bounds used by the dynamic program. The following lemma lets us choose one division while controlling several counts simultaneously.

\paragraph{Dividing a multiset of columns.}
\begin{lemma}[Division with prescribed column multiplicities]\label{lem:split}
Let $A\in\mathbb Q^{r\times d}$ have columns $A_1,\ldots,A_d$. For each $\ell$, let $x_\ell$ be a nonnegative integer giving the number of occurrences of column $A_\ell$. Write $b=Ax=\sum_{\ell=1}^d x_\ell A_\ell$. Suppose that the sum of the absolute values in each column is at most $H$. Then there are nonnegative integer vectors $x^{(1)},x^{(2)}$ such that $x^{(1)}+x^{(2)}=x$ and, for each part $s\in\{1,2\}$ and each row $r'$,
\[
 \left|(Ax^{(s)})_{r'}-\frac{b_{r'}}2\right|\le H.
\]
Here $x^{(s)}_\ell$ is the number of occurrences of column $A_\ell$ placed in part $s$.
\end{lemma}
\begin{proof}
The fractional vector $x/2$ gives exactly half the total in every row, since $A(x/2)=b/2$. The first assertion of Lemma~4 of Jansen and Rohwedder~\cite{jr} (arXiv:1803.04744v4) gives an integer vector $\bar x$, with $0\le\bar x_\ell\le x_\ell$ for every $\ell$, satisfying
\[
 \left\|A\bar x-\tfrac12 Ax\right\|_\infty\le\operatorname{herdisc}(A).
\]
Here $\operatorname{herdisc}(A)$ denotes the hereditary discrepancy of $A$. By their Theorem~7, due to Beck and Fiala~\cite{bf}, the hypothesis on the column sums gives $\operatorname{herdisc}(A)\le H$.

Set $x^{(1)}=\bar x$ and $x^{(2)}=x-\bar x$. These are nonnegative integer vectors whose sum is $x$. The displayed inequality gives the required bound for the first part. For the second part,
\[
 Ax^{(2)}-\tfrac12 b=A(x-x^{(1)})-\tfrac12 b=-\left(Ax^{(1)}-\tfrac12 b\right).
\]
Thus the deviations in each row have the same absolute value for both parts.
\end{proof}

\paragraph{The columns used at one node.}
Consider a node $v$ at depth $i<h$. Its collection of machines has already been chosen. For each machine in the collection, we define a column describing its contribution to the counts that we want to divide.

Recall that job type $j$ belongs to size group $u=u(a(j))$, where $a(j)$ is its processing-time class. It is rare at depth $i$ if $b_j/2^i<s_u$, where $s_u=(2u)^{-3}$. Here $b_j$ is the number of jobs of type $j$ in the entire instance. Thus the depths at which $j$ is rare depend only on $b_j$ and $u$. Let $f(j)$ be the first such depth, and set $f(j)=\infty$ if $j$ is never rare at depths $0,\ldots,h$.

The column for a machine contains the following entries.
\begin{enumerate}
\item \emph{Number of machines.} Enter $1$ in the machine-count row.
\item \emph{Numbers of jobs of each class and each type.} For every class $a$, enter the number of jobs of class $a$ on this machine divided by $u(a)$. For every type $j$, enter the number of jobs of type $j$ on this machine divided by $u(a(j))$. In this existence proof we include a row for every type, even at depths where its individual count is omitted from the table.
\item\label{row:first-rare} \emph{Jobs whose types first become rare at a specified depth.} For each size group $u$ and each first depth $t$, enter the number of jobs on this machine whose types belong to size group $u$ and satisfy $f(j)=t$, divided by $u$. For a fixed pair $(u,t)$, this row counts the same set of types at every node of the tree.
\item\label{row:next-rare} \emph{Jobs whose types are rare at the next depth.} For each size group $u$, enter the number of jobs on this machine whose types belong to size group $u$ and are rare at depth $i+1$, divided by $u$. This row includes types that were already rare at depth $i$ as well as types that first become rare at depth $i+1$.
\end{enumerate}
Take the distinct column vectors $A_1,\ldots,A_d$ occurring among the machines at $v$. Let $x_\ell$ be the number of machines at $v$ with column $A_\ell$. Then $Ax$ gives the row totals in this collection. After applying Lemma~\ref{lem:split}, put $x^{(1)}_\ell$ machines with column $A_\ell$ in the first child and the remaining $x^{(2)}_\ell$ machines with that column in the second child. Since machines with the same column have the same contribution to every row, this realizes the two row-total vectors $Ax^{(1)}$ and $Ax^{(2)}$.

\paragraph{The sum of the entries in one column.}
We verify the hypothesis of Lemma~\ref{lem:split} with $H=12$. Fix one machine and let $c_a$ be its number of jobs of class $a$. Each job of class $a$ contributes $1/u(a)$ to its class row and $1/u(a)$ to its type row. It contributes to at most one row in item~\ref{row:first-rare}, since its type has a unique first depth $f(j)$. It contributes to at most one row in item~\ref{row:next-rare}, since it belongs to a unique size group. A job counted in both items contributes $1/u(a)$ to each of those two rows. Thus its total contribution over all rows is at most $4/u(a)$.

Including the entry $1$ for the machine itself, its column sum is at most $1+4\sum_a c_a/u(a)$. Since $u(a)$ is the largest power of two at most $k/a$, we have $k/a<2u(a)$. Hence $1/u(a)<2a/k$. Each representative job in class $a$ has scaled processing time greater than $a$, so $\sum_a ac_a$ is at most the load of this machine. Using the capacity bound $k+4$, we obtain
\[
 \sum_a\frac{c_a}{u(a)}\le\frac{2}{k}\sum_a ac_a\le\frac{2(k+4)}{k}.
\]
All entries are nonnegative. The absolute column sum is therefore at most $1+8(k+4)/k=9+32/k<12$, where the last inequality uses $k\ge13$. This verifies the hypothesis of Lemma~\ref{lem:split} for each column. Its multiplicity $x_\ell$ may be arbitrarily large.

\paragraph{Deviations of the machine, class, and type counts.}
Apply Lemma~\ref{lem:split} at every internal node. First consider a row that counts the same quantity throughout the tree. This includes the machine-count row, every class and type row from item~2, and the row for each fixed pair $(u,t)$ from item~\ref{row:first-rare}.

Let $S$ be the total of this row at the root. We prove that at each node of depth $i$, its row total $X$ satisfies
\[
 \left|X-\frac{S}{2^i}\right|\le2H.
\]
At the root, $X=S$. For the induction step, write $e=X-S/2^i$ for the parent's deviation. By Lemma~\ref{lem:split}, the row total in either child has the form $X/2+\delta$, where $|\delta|\le H$. The child's deviation from its own depth average is
\[
 \left(\frac X2+\delta\right)-\frac{S}{2^{i+1}}
 =\frac12\left(X-\frac{S}{2^i}\right)+\delta=\frac e2+\delta.
\]
If $|e|\le2H$, the absolute value of this expression is at most $H+H=2H$. Induction proves the bound at every depth.

For the machine-count row this gives $|z-m/2^i|\le2H$. For a class $a$, the root row total is $N_a/u(a)$, and a node containing $z_a$ jobs of this class has row total $z_a/u(a)$. Thus
\[
 \left|\frac{z_a}{u(a)}-\frac{N_a}{2^iu(a)}\right|\le2H.
\]
Multiplying by $u(a)$ gives $|z_a-N_a/2^i|\le2Hu(a)$. The same calculation for a recorded type $j$ gives $|y_j-b_j/2^i|\le2Hu(a(j))$.

We also need this conclusion for item~\ref{row:first-rare}. Fix a size group $u$ and a depth $t$. At any node of depth $i$, the number of jobs in this group whose types have $f(j)=t$ differs from its global depth-$i$ average by at most $2Hu$. The factor $u$ appears because the row contains the job count divided by $u$.

\paragraph{The total number of rare jobs.}
Fix a size group $u$. Let $\mathcal T_u=\{j:u(a(j))=u\}$ be the set of all representative types in this size group. For each depth $i$, let
\[
 A_i=\{j\in\mathcal T_u:b_j/2^i<s_u\}.
\]
Thus $A_i$ is the subset of $\mathcal T_u$ consisting of the types that are rare at depth $i$. Once a type becomes rare, it stays rare, because its average halves at every division. Hence $A_i\subseteq A_{i+1}$.

\begin{lemma}[Number of rare jobs at a node]\label{lem:rare}
Every node at depth $i$ contains at most $5ks_u+4Hu$ jobs whose types belong to $A_i$.
\end{lemma}
\begin{proof}
For a node $v$ and a set $S\subseteq\mathcal T_u$ of types, let $C_v(S)$ be the number of jobs on the machines at $v$ whose types belong to $S$. The entire instance contains $\sum_{j\in S}b_j$ such jobs. Since the $2^i$ nodes at depth $i$ partition all machines, the average count for this set over those nodes is $2^{-i}\sum_{j\in S}b_j$. Define
\[
 E_i=\max_{v\text{ at depth }i}\left|C_v(A_i)-\frac1{2^i}\sum_{j\in A_i}b_j\right|.
\]
We first prove by induction that $E_i\le4Hu$. At the root the actual count equals the global count, so $E_0=0$.

\emph{Step 1. Bound the parent's count for the types that will be rare in its children.}
Fix a parent $v$ at depth $i<h$. Write $B=A_{i+1}\setminus A_i$. The types in $A_i$ were already rare at the parent's depth. The types in $B$ first become rare at depth $i+1$. Their disjoint union is $A_{i+1}$.

For the previously rare types $A_i$, the definition of $E_i$ gives
\[
 \left|C_v(A_i)-\frac1{2^i}\sum_{j\in A_i}b_j\right|\le E_i.
\]
For the newly rare types $B$, use item~\ref{row:first-rare} with the fixed pair $(u,i+1)$. Indeed, within $\mathcal T_u$, the condition $j\in B$ is exactly the condition $f(j)=i+1$. The deviation bound for this row, proved above, gives
\[
 \left|C_v(B)-\frac1{2^i}\sum_{j\in B}b_j\right|\le2Hu.
\]
This bound concerns the number of jobs of these types at the parent. That is why the denominator is $2^i$.

Since $A_i$ and $B$ are disjoint, $C_v(A_{i+1})=C_v(A_i)+C_v(B)$. The corresponding global counts add in the same way. Consequently,
\[
\begin{aligned}
 C_v(A_{i+1})-\frac1{2^i}\sum_{j\in A_{i+1}}b_j
 ={}&\left(C_v(A_i)-\frac1{2^i}\sum_{j\in A_i}b_j\right)\\
 &+\left(C_v(B)-\frac1{2^i}\sum_{j\in B}b_j\right).
\end{aligned}
\]
The first term has absolute value at most $E_i$, and the second has absolute value at most $2Hu$. The triangle inequality therefore gives
\begin{equation}\tag{4.1}\label{eq:rare-parent}
 \left|C_v(A_{i+1})-\frac1{2^i}\sum_{j\in A_{i+1}}b_j\right|\le E_i+2Hu.
\end{equation}

\emph{Step 2. Bound the child's count relative to half the parent's actual count.}
Let $w$ be either child of $v$. We now use item~\ref{row:next-rare} for the division at $v$. In the matrix for this division, consider the row for size group $u$. Its entry for a machine is the number of jobs on that machine whose types lie in $A_{i+1}$, divided by $u$. In particular, this row counts jobs of types in both $A_i$ and $B$, since both belong to $A_{i+1}$.

Summing this row over the machines of the parent $v$ gives $C_v(A_{i+1})/u$. Summing the same row over the machines selected for the child $w$ gives $C_w(A_{i+1})/u$. Lemma~\ref{lem:split} says that the selected row sum differs from half the parent's row sum by at most $H$. For this particular row, its assertion is exactly
\[
 \left|\frac{C_w(A_{i+1})}{u}-\frac12\,\frac{C_v(A_{i+1})}{u}\right|\le H.
\]
Multiplying by $u$ gives
\begin{equation}\tag{4.2}\label{eq:rare-child}
 \left|C_w(A_{i+1})-\tfrac12 C_v(A_{i+1})\right|\le Hu.
\end{equation}
Thus \eqref{eq:rare-child} follows from one application of Lemma~\ref{lem:split} at the current division. It compares the child with half the actual count at its own parent.

\emph{Step 3. Compare the child's count with the global average at depth $i+1$.}
Half the depth-$i$ average for the set $A_{i+1}$ is its depth-$(i+1)$ average. Hence
\[
\begin{aligned}
 C_w(A_{i+1})-\frac1{2^{i+1}}\sum_{j\in A_{i+1}}b_j
 ={}&\left(C_w(A_{i+1})-\tfrac12 C_v(A_{i+1})\right)\\
 &+\tfrac12\left(C_v(A_{i+1})-\frac1{2^i}\sum_{j\in A_{i+1}}b_j\right).
\end{aligned}
\]
By \eqref{eq:rare-child}, the first term has absolute value at most $Hu$. By \eqref{eq:rare-parent}, the second term has absolute value at most $(E_i+2Hu)/2$. This holds for every child $w$ at depth $i+1$. Taking the maximum over these children gives
\[
 E_{i+1}\le Hu+\frac{E_i+2Hu}{2}.
\]
If $E_i\le4Hu$, then $E_{i+1}\le Hu+(4Hu+2Hu)/2=4Hu$. Since $E_0=0$, induction gives $E_i\le4Hu$ at every depth.

\emph{Step 4. Bound the average number of rare jobs.}
Recall that $\mathcal T_u$ contains all representative types of the fixed size group $u$. By Lemma~\ref{lem:compress}, $|\mathcal T_u|\le5k$. Since $A_i\subseteq\mathcal T_u$, the sum below has at most $5k$ terms. Moreover, every $j\in A_i$ satisfies $b_j/2^i<s_u$ by the definition of $A_i$. It follows that
\[
 \frac1{2^i}\sum_{j\in A_i}b_j
 =\sum_{j\in A_i}\frac{b_j}{2^i}\le |A_i|s_u\le5ks_u.
\]
Thus $5ks_u$ bounds the average number of these jobs per node at depth $i$. Step~3 bounds the deviation of any one node from that average by $4Hu$. For every node $v$ at depth $i$, we therefore have
\[
 C_v(A_i)\le\frac1{2^i}\sum_{j\in A_i}b_j+E_i\le5ks_u+4Hu.
\]
This proves the lemma.
\end{proof}

\paragraph{Acceptance of the root.}
Associate with each node the table entry obtained by counting the machines, the jobs of each class, and the jobs of each recorded type in its collection. The individual deviation bounds show that the machine count, every class count, and every recorded type count lie in their prescribed ranges. Lemma~\ref{lem:rare} gives the remaining condition on an entry, namely the upper bound on the sum of its rare-type counts in each size group. Thus the algorithm enumerates the entry associated with every node.

At a leaf, all type counts are recorded. The fixed representative schedule assigns exactly those jobs to the machines of the leaf with scaled load at most $k+3$ on each machine. Hence the class totals agree with the type counts, and the leaf test at capacity $k+4$ accepts.

Now consider an internal node whose two child entries are accepted. For its division, Lemma~\ref{lem:split} gave $x^{(1)}+x^{(2)}=x$, so every machine occurrence was placed in exactly one child. Therefore the two machine counts add to the parent machine count, and the two counts of every class add to its parent class total. Each type recorded at the parent is also recorded in both children. Its two child counts likewise add to its parent count. Thus the two child entries satisfy every equality in the parent test.

Working upwards from the leaves, the dynamic program accepts the entry at every node. The root contains all $m$ machines and all the jobs of the fixed representative schedule. Its counts are $z=m$, $z_a=N_a$ for every class $a$, and $y_j=b_j$ for every type recorded at the root. These are precisely the prescribed root counts. Hence every feasible candidate $T$ is accepted.

\section{Counting the entries}\label{sec:count}
Fix a candidate makespan $T$. The algorithm computes one table $\mathcal D_i$ for each depth $i$. Each entry describes possible counts for one node at that depth. An accepted leaf entry stores one assignment to its specified machines. An accepted internal entry stores one pair of child entries whose counts add to its own as required in Section~\ref{sec:table}. One pair suffices because the parent test uses only the counts specified in the entry. Section~\ref{sec:recover} recovers the prescribed jobs from the selected leaf assignments.

\paragraph{Example.}
Suppose a parent uses the same accepted leaf entry $e$ for both children, and $e$ specifies one machine. Then each child receives one machine with the job counts given by $e$. The two machines are distinct. The leaf table stores $e$ once, and the reconstruction uses it twice.

\begin{lemma}\label{lem:table-size}
For every candidate $T$ and every depth $i$, the table $\mathcal D_i$ contains at most $2^{O(k)}$ distinct candidate entries.
\end{lemma}
\begin{proof}
Fix $i$. We count the possible vectors
\[
 e=\bigl(z,(z_a)_{1\le a\le k-1},(y_j)_{j\in R_i}\bigr).
\]
Here $z$ counts the machines at one node, $z_a$ counts the jobs of class $a$ on these machines, and $y_j$ counts the jobs of recorded representative type $j$ on the same machines. Recall that $v_j(i)=b_j/2^i$ is the average count of type $j$ over the $2^i$ nodes at depth $i$ when the schedule contains all $b_j$ jobs of that type.

For a type in size group $u$, the thresholds are $s_u=(2u)^{-3}$ and $M_u=256u^2$. Types with $v_j(i)>M_u$ have no individual coordinate in the entry. We count the coordinates for types with $s_u\le v_j(i)\le M_u$ in Step~3 and those for rare types, with $v_j(i)<s_u$, in Steps~4 and~5. All logarithms are to base two.

\paragraph{Step 1. Count the choices for the machine coordinate.}
The machine count satisfies
\[
 \left|z-\frac{m}{2^i}\right|\le2H,\qquad H=12.
\]
This interval has length $4H$, so it contains at most $4H+1=49$ integers. Thus there are at most $49$ choices for $z$, independently of $m$ and $i$.

\paragraph{Step 2. Count the choices for the class coordinates.}
Fix a size group $u$. By Lemma~\ref{lem:classes}, at most $\lfloor k/u\rfloor$ classes have $u(a)=u$. For each such class, its coordinate satisfies
\[
 \left|z_a-\frac{N_a}{2^i}\right|\le2Hu.
\]
Thus one class coordinate has at most $4Hu+1$ integer choices. For all class coordinates in this size group together, we obtain at most $(4Hu+1)^{\lfloor k/u\rfloor}$ choices.

Multiply over the powers of two $u\le k$. Since $H=12$ is constant, $4Hu+1=2^{O(\log(2u))}$. The number of choices for all class coordinates is therefore at most
\[
 \prod_{u=1,2,4,\ldots\le k}(4Hu+1)^{\lfloor k/u\rfloor}
 \le 2^{\,O\left(\sum_{u=1,2,4,\ldots\le k}(k/u)\log(2u)\right)}.
\]
To evaluate the exponent, put $u=2^t$. This gives
\[
 \sum_{u=1,2,4,\ldots\le k}\frac{k}{u}\log(2u)
 =k\sum_{t=0}^{\lfloor\log k\rfloor}\frac{t+1}{2^t}=O(k),
\]
since the infinite series converges. Hence all class coordinates together have at most $2^{O(k)}$ choices.

\paragraph{Step 3. Count the choices for types with $s_u\le v_j(i)\le M_u$.}
Fix a size group $u$. We first bound how many of its types satisfy $s_u\le v_j(i)\le M_u$. We then multiply the numbers of choices for their coordinates.

\emph{First, fix one class $a$ with $u(a)=u$.}
Recall that $b$ is the index of a multiplicity group $G_{a,b}$, whereas $b_j$ is the number of jobs in one representative type $j$ obtained from a block of this group.

Suppose that $G_{a,b}$ gives a type $j$ with $s_u\le v_j(i)\le M_u$. Since $v_j(i)=b_j/2^i$, we have $2^i s_u\le b_j\le2^iM_u$. Also, with $B_u=(2u)^8$, Lemma~\ref{lem:compress} gives
\[
 B_u^b\le b_j<5uB_u^{b+1}=5uB_u\,B_u^b.
\]
Combining $2^is_u\le b_j$ with the strict upper bound on $b_j$ gives $2^is_u/(5uB_u)<B_u^b$. Combining $B_u^b\le b_j$ with $b_j\le2^iM_u$ gives the other bound. Thus
\[
 \frac{2^i s_u}{5uB_u}<B_u^b\le2^iM_u.
\]

\emph{At most three indices $b$ are possible.}
Write $L=2^is_u/(5uB_u)$ and $U=2^iM_u$. The ratio of the endpoints is
\[
 \frac UL=5uB_u\frac{M_u}{s_u}=5\cdot2^{19}u^{14}<2^{24}u^{24}=B_u^3.
\]
Suppose four distinct indices $b_1<b_2<b_3<b_4$ were possible. Then
\[
 U\ge B_u^{b_4}>B_u^{b_3}>B_u^{b_2}>B_u^{b_1}>L>0.
\]
In particular, $U\ge B_u^{b_4}$ and $L<B_u^{b_1}$. Since $b_4-b_1\ge3$, it follows that
\[
 \frac UL\ge\frac{B_u^{b_4}}{L}>\frac{B_u^{b_4}}{B_u^{b_1}}
 =B_u^{b_4-b_1}\ge B_u^3.
\]
This contradicts $U/L<B_u^3$. Consequently, for a fixed class $a$ and depth $i$, at most three groups $G_{a,b}$ contribute types under consideration.

\emph{Next, count the types in size group $u$.}
Lemma~\ref{lem:compress} gives at most $O(\sqrt{u\log(2u)})$ representative types per group $G_{a,b}$. With at most three contributing groups, one class therefore supplies at most $O(\sqrt{u\log(2u)})$ such types. There are at most $k/u$ classes in size group $u$. Hence the number $N_u$ of types under consideration in the entire size group satisfies
\[
 N_u=O\!\left(\frac{k}{u}\sqrt{u\log(2u)}\right).
\]

\emph{Finally, count the choices for those types.}
Each coordinate $y_j$ satisfies $|y_j-v_j(i)|\le2Hu$, so it has at most $4Hu+1$ choices. The number of choices for all these coordinates in one size group is therefore at most
\[
 (4Hu+1)^{N_u}=2^{N_u\log(4Hu+1)}.
\]
Here $H=12$ is constant. Since $u\ge1$, we have $4Hu+1=48u+1\le49u$, and hence $\log(4Hu+1)=O(\log(2u))$. This explains the final factor $\log(2u)$ when we substitute the bound on $N_u$ and multiply over the size groups:
\begin{equation}\tag{4}\label{eq:ordinary-count}
 \prod_{u=1,2,4,\ldots\le k}(4Hu+1)^{N_u}
 \le 2^{\,O\left(\sum_{u=1,2,4,\ldots\le k}
 (k/u)\sqrt{u\log(2u)}\,\log(2u)\right)}.
\end{equation}
Substituting $u=2^t$, the sum in the exponent becomes
\[
 k\sum_{t=0}^{\lfloor\log k\rfloor}\frac{(t+1)^{3/2}}{2^{t/2}}=O(k).
\]
Hence all type coordinates considered in Step~3 together have at most $2^{O(k)}$ choices.

\paragraph{Step 4. Count the rare-type vectors in one size group.}
Fix a size group $u$, and let $R$ be the number of its types that are rare at depth $i$. By Lemma~\ref{lem:compress}, the entire size group has at most $5k$ representative types, so $R\le5k$. Give the rare types a fixed order and write their counts as $(y_1,\ldots,y_R)$.

Lemma~\ref{lem:rare} controls the sum of these coordinates:
\[
 \sum_{j=1}^R y_j\le4Hu+5ks_u=4Hu+\frac{5k}{8u^3}.
\]
We use this bound to count the entire vector.

For any nonnegative integer $v$, the number of vectors of $R$ nonnegative integers with total at most $v$ is $\binom{R+v}{v}$. Indeed, append the coordinate $v-\sum_j y_j$. The resulting $R+1$ nonnegative coordinates sum to exactly $v$. Counting the distributions of $v$ identical units among these $R+1$ coordinates gives the formula~\cite[Section~1.2]{stanley}.

Put $v_1=4Hu$ and $v_2=\lfloor5k/(8u^3)\rfloor$. Every admissible rare-type vector has integer total at most $v_1+v_2$. The number of such vectors is thus at most $\binom{R+v_1+v_2}{v_1+v_2}$.

For nonnegative integers $R,v_1,v_2$, we use
\[
 \binom{R+v_1+v_2}{v_1+v_2}\le
 \binom{R+v_1}{v_1}\binom{R+v_2}{v_2}.
\]
This follows from the factorial formula for binomial coefficients~\cite[Section~1.2]{stanley}. Cancelling factorials and comparing the factors gives
\[
 \begin{aligned}
 \frac{\binom{R+v_1+v_2}{v_1+v_2}}{\binom{R+v_1}{v_1}}
 &=\prod_{t=1}^{v_2}\left(1+\frac{R}{v_1+t}\right)\\
 &\le\prod_{t=1}^{v_2}\left(1+\frac Rt\right)
 =\binom{R+v_2}{v_2}.
 \end{aligned}
\]
The inequality holds term by term because $v_1+t\ge t$. If $v_2=0$, both products are empty and equal one.

To estimate each factor, we use $\binom{n}{k}\le(en/k)^k$ for $1\le k\le n$~\cite[Appendix~C.1, Eq.~(C.5)]{clrs}. Substituting $n=R+v$ and $k=v$ gives $\binom{R+v}{v}\le[e(1+R/v)]^v$ for $v\ge1$.
\begin{itemize}
\item For the first factor, $v_1=4Hu$ and $R\le5k$. Hence $R/v_1=O(k/u)$, giving
\[
 \binom{R+v_1}{v_1}\le2^{\,O(u\log(2+k/u))}.
\]
\item For the second factor, if $v_2=0$, the factor equals one. Otherwise, let $x=5k/(8u^3)\ge1$. Since $x/2\le\lfloor x\rfloor\le x$, we have $v_2=O(k/u^3)$ and $R/v_2=O(u^3)$. Thus
\[
 \binom{R+v_2}{v_2}\le2^{\,O((k/u^3)\log(2u))}.
\]
\end{itemize}
Multiplying gives the following bound on the number of rare-type vectors in one size group:
\begin{equation}\tag{5}\label{eq:rare-count}
 2^{\,O\left(u\log(2+k/u)+\frac{k}{u^3}\log(2u)\right)}.
\end{equation}

\paragraph{Step 5. Multiply the rare-type bounds over all size groups.}
When we multiply \eqref{eq:rare-count} over the powers of two $u\le k$, the exponents add. We bound the two sums separately.

For the first sum, let $U$ be the largest power of two at most $k$, so $U\le k<2U$. Write $u=U/2^r$, starting with the largest size group. Then $u\le k/2^r$ and $k/u<2^{r+1}$. Therefore
\[
 u\log(2+k/u)=O\!\left(\frac{k(r+1)}{2^r}\right).
\]
Summing over $r$ gives $O(k)$.

For the second sum, start with the smallest size group and write $u=2^t$. Then
\[
 \sum_{u=1,2,4,\ldots\le k}\frac{k}{u^3}\log(2u)
 =k\sum_{t=0}^{\lfloor\log k\rfloor}\frac{t+1}{8^t}=O(k).
\]
Both exponent sums are $O(k)$. Hence all rare-type coordinates, over all size groups together, have at most $2^{O(k)}$ choices.

\paragraph{Step 6. Bound the table size and the time per candidate.}
For the fixed depth $i$, we have obtained the following bounds.
\begin{center}
\begin{tabular}{@{}ll@{}}\toprule
Coordinates of one entry in $\mathcal D_i$ & Number of choices\\
\midrule
Machine count $z$ & At most $49$\\
All class counts $z_a$ & $2^{O(k)}$\\
All type counts with $s_u\le v_j(i)\le M_u$ & $2^{O(k)}$\\
All rare-type counts & $2^{O(k)}$\\
\bottomrule\end{tabular}
\end{center}
Multiplying gives
\[
 |\mathcal D_i|\le49\cdot2^{O(k)}\cdot2^{O(k)}\cdot2^{O(k)}=2^{O(k)}.
\]
This proves the claim for the number of distinct entries in one table.
\end{proof}

The algorithm can generate these entries within this bound up to polynomial factors in $k$ and $\log(2n)$. In particular, for the rare types of size group $u$, enumerate the multisets of type indices in nondecreasing order with total multiplicity at most $\lfloor4Hu+5ks_u\rfloor$. Each multiset gives one vector of counts. The algorithm then checks the individual bounds on its coordinates. This uses the sum restriction during enumeration.

At a leaf, Section~\ref{sec:table} gives a cost of $2^{O(k)}$ per entry. At an internal depth, suppose each of two consecutive tables has at most $N=2^{Ck}$ entries. Testing every proposed parent against every pair of accepted child entries requires at most $N^3$ tests. Since $N^3=2^{3Ck}$, this is still $2^{O(k)}$. Each test compares only polynomially many coordinates in $k$. For an accepted parent, the algorithm stores one successful pair.

Finally, the tree has $h+1=1+\lceil\log_2m\rceil$ depths. There is one table per depth, so the total number of candidate entries over all tables is at most $(h+1)2^{O(k)}$. Since $m\le n$, the running time of the dynamic program for one candidate makespan $T$ is
\[
 2^{O(k)}\operatorname{poly}(\log(2n)).
\]

\section{Recovering the prescribed jobs}\label{sec:recover}
Fix a candidate makespan $T$ accepted by the dynamic program. Recall that $p'_j$ is the rounded processing time of job $j$ and that $p''_j=p'_j/\Delta$ is its scaled processing time. Until Step~7, all loads are measured in these scaled units.

The accepted solution specifies a slot for each representative job position on each machine. It gives the correct total number of slots in every processing-time class. Within a class, however, the number of slots labeled with a particular representative type can differ from its prescribed multiplicity. For example, in the $k=64$ instance, the two types in class $16$ have $6400$ jobs each, whereas the selected solution can give them $6480$ and $6320$ slots. Their sum is correct. We first use this equality to correct the individual multiplicities. We then assign the original jobs to the machines.

\paragraph{Step 1. Read the selected leaf assignments and count their configurations.}
Recall that $\mathcal D_i$ is the table for depth $i$. With each accepted row at an internal depth, the algorithm stores the row numbers of the two rows in $\mathcal D_{i+1}$ used to accept it. With each accepted leaf row, it stores one assignment to the machines specified by that row.

Let $t_i(r)$ be the number of nodes at depth $i$ that use row $r$ in the reconstruction selected by the accepted root row. The root row has count one. To compute the counts at depth $i+1$, initially set them all to zero. For each row $r$ of $\mathcal D_i$ with $t_i(r)>0$, read its two stored child row numbers $r_1,r_2$. Add $t_i(r)$ to the count of $r_1$ and add $t_i(r)$ to the count of $r_2$.

After all rows of $\mathcal D_i$ have been processed, $t_{i+1}(r')$ is the total number of nodes at depth $i+1$ using row $r'$. Indeed, each of the $t_i(r)$ uses of parent row $r$ contributes one use of its first child row and one use of its second. Every child has exactly one parent. This argument also explains why both additions are made when the two row numbers coincide.

A \emph{configuration} $C$ specifies, for one machine in a stored leaf assignment, the number $C_j$ of slots labeled with each representative type $j$. Let $h$ be the leaf depth. If the assignment stored with leaf row $r$ uses $q_r(C)$ machines with configuration $C$, then the selected reconstruction uses
\[
m_C=\sum_{r:\,t_h(r)>0}t_h(r)\,q_r(C)
\]
machines with that configuration. This formula applies also when the root itself is a leaf. There are at most $2^{O(k)}$ used configurations, since the leaf table has $2^{O(k)}$ rows and each leaf assignment contains at most $25$ machines.

Write $b_j$ for the prescribed multiplicity of representative type $j$. We can now compute the actual number of slots labeled $j$ directly:
\[
b'_j=\sum_C m_C C_j.
\]
Let $a(j)$ be the class of type $j$, and let $N_a$ be the prescribed number of jobs in class $a$. The root specifies $N_a$, and the class counts of the children sum to the class count of their parent. Therefore the selected leaf assignments satisfy
\begin{equation}\tag{6}\label{eq:exact}
\sum_{j:\,a(j)=a} b'_j=N_a=\sum_{j:\,a(j)=a} b_j.
\end{equation}
The same argument for machine counts gives $\sum_C m_C=m$. Each machine has initial scaled load at most $k+4$, by the leaf acceptance test.

\paragraph{Step 2. Bound the error for one representative type.}
Fix a type $j$, and put $u=u(a(j))$. If its count is recorded at the root, the root requires exactly $b_j$ copies. The count is preserved at every subsequent partition, so $b'_j=b_j$.

Otherwise, let $i$ be the smallest depth at which $b_j/2^i\le M_u$, where $M_u=256u^2$. Such a depth exists because every type is recorded at a leaf. Since the root omits this type, $i>0$. By minimality, $b_j/2^{i-1}>M_u$. Dividing this last inequality by two gives
\[
 M_u/2<b_j/2^i\le M_u.
\]
At depth $i-1$ the parent records the class total but has no individual count for $j$. Its two children must reproduce the parent class total. At depth $i$ each child records a count for $j$ for the first time. From this depth onwards, every partition preserves that individual count. For instance, for either frequent type in class $16$ of our example the reference count is $6400>4096=M_u$ at the root and $3200\le4096$ at depth one.

Write $y_j(v)$ for the integer count recorded at node $v$ of depth $i$ in the selected reconstruction. Its descendants have exactly $y_j(v)$ slots labeled $j$ in total. The $2^i$ nodes at depth $i$ therefore account for all $b'_j$ such slots. Each selected row satisfies $|y_j(v)-b_j/2^i|\le2Hu$, where $H=12$. Consequently,
\[
 |b'_j-b_j|
 =\left|\sum_{v\text{ at depth }i}(y_j(v)-b_j/2^i)\right|
 \le 2^i\,2Hu .
\]

The preceding strict inequality gives $2^i<2b_j/M_u$. Substituting $M_u=256u^2$ and $H=12$, we obtain
\begin{equation}\tag{7}\label{eq:error}
|b'_j-b_j|<\frac{4Hu}{M_u}\,b_j=\frac{3}{16u}\,b_j\le \frac{b_j}{2u}.
\end{equation}
Thus the final weak bound in \eqref{eq:error} applies to every type.

To see what must be corrected, suppose provisionally that each whole job can use only a slot bearing its own type label. If $b'_j>b_j$, then $b'_j-b_j$ such slots remain empty. If $b'_j<b_j$, then $b_j-b'_j$ jobs of this type have no slot with their label. In class $16$, there are $6480$ slots for the first $6400$ jobs and $6320$ slots for the other $6400$ jobs. Hence $80$ slots of the first type remain empty and $80$ jobs of the second type lack a slot. Equation~\eqref{eq:exact} shows that within each class the number of empty slots equals the number of jobs lacking a slot. Step~3 uses a fractional assignment to correct this discrepancy while controlling the load of each machine.

\paragraph{Step 3. Correct the multiplicities within each class.}
Fix a nonempty class $a$ and put $\rho_a=1/(2u(a))$. In every slot labeled $j$ in this class, keep a fraction $1-\rho_a$ of type $j$. Across its $b'_j$ slots this uses $(1-\rho_a)b'_j$ units of type $j$. By \eqref{eq:error},
\[
(1-\rho_a)b'_j\le (1-\rho_a)(1+\rho_a)b_j\le b_j.
\]
Hence the remaining supply $r_j=b_j-(1-\rho_a)b'_j$ is nonnegative.

The $N_a$ slots of class $a$ include all slots whose labels $j$ satisfy $a(j)=a$. In each such slot, whatever its label, put an additional fraction $r_j/N_a$ of every type $j$ in this class. To compute the total fraction added to one slot, first sum the remaining supplies. There are $N_a$ jobs in the class, and the first assignment used $1-\rho_a$ units in each of its $N_a$ slots. Thus
\[
 \sum_{j:\,a(j)=a}r_j
 =\sum_{j:\,a(j)=a} b_j-(1-\rho_a)\sum_{j:\,a(j)=a}b'_j
 =N_a-(1-\rho_a)N_a=\rho_a N_a.
\]
Dividing by $N_a$ shows that the fractions added to this one slot sum to $\rho_a$. Together with its initial fraction $1-\rho_a$, they fill exactly one slot. Now fix one type $j$. Across the class, its $b'_j$ labeled slots initially received $(1-\rho_a)b'_j$ units of this type. All $N_a$ slots then received $r_j/N_a$ units each. Their total is $(1-\rho_a)b'_j+r_j=b_j$, the prescribed supply.

In the $k=64$ example, $u(16)=4$, so we keep $7/8$ in each slot. This uses $5670$ units of the first type and $5530$ of the second. Their remaining supplies are $730$ and $870$. Each of the $12800$ slots receives the fractions $730/12800$ and $870/12800$. They sum to $1/8$, and the resulting totals are $6400$ units of each type.

\paragraph{Step 4. Bound the increase in machine load.}
A slot of class $a$ keeps a fraction $1-\rho_a$ of its original type. Only the remaining fraction $\rho_a$ changes. All types of this class have scaled processing times in $(a,a+1]$, so replacing one unit of the original type by one unit of any other type in the class increases its processing time by at most one. More explicitly, let $w_j$ be the scaled processing time of the type labeling this slot. Each type added to the slot has scaled processing time at most $w_j+1$. The added fractions sum to $\rho_a$, so the new load of this slot is at most
\[
 (1-\rho_a)w_j+\rho_a(w_j+1)=w_j+\rho_a .
\]
Thus the load of this slot increases by at most $\rho_a$.

Consider a machine with $c_a$ slots of each class $a$. Since $u(a)$ is the largest power of two at most $k/a$, we have $k/a<2u(a)$, and hence $\rho_a<a/k$. Furthermore, each original class-$a$ slot had processing time greater than $a$. Thus $\sum_a ac_a$ is at most the initial load of the machine, which was at most $k+4$. Its load increase is consequently bounded by
\begin{equation}\tag{8}\label{eq:slot-increase}
\sum_a c_a\rho_a\le \frac1k\sum_a ac_a\le \frac{k+4}{k}\le 2.
\end{equation}
We have obtained a fractional assignment with the prescribed representative multiplicities and scaled load at most $k+6$ per machine.

\paragraph{Step 5. Replace each representative by the rounded jobs in its block.}
Recall that a representative type $j$ stands for one block of rounded jobs. Suppose the block contains $n_x$ jobs of scaled rounded size $x$, for each size $x$ in the block. The representative has multiplicity $b_j=\sum_x n_x$ and processing time equal to the block average
\[
w_j=\frac{1}{b_j}\sum_x n_x\,x.
\]
Whenever a slot contains fraction $\lambda$ of type $j$, replace it by fraction $\lambda n_x/b_j$ of each size $x$ in the block. These fractions sum to $\lambda$. Their contribution to the load is
\[
\sum_x \frac{\lambda n_x}{b_j}x=\lambda w_j.
\]
Thus every slot keeps exactly its previous load. Across all slots, Step~3 assigned $b_j$ units of the representative, so the replacement assigns exactly $b_jn_x/b_j=n_x$ units of size $x$.

We now have a fractional assignment of the retained rounded jobs themselves, with their exact multiplicities and with load at most $k+6$ per machine. The remaining task is to assign whole jobs while retaining the additive $O(n)$ term in the running time.

\emph{The assignment variables of the slot LP.}
Let $\ell$ be a retained job in the block represented by type $j$, let $a=a(j)$, and let $s$ be a slot. The variable $y_{s\ell}$ is the fraction of this particular job assigned to slot $s$. Steps~3 and~5 give
\[
 y_{s\ell}=\begin{cases}
 (1-\rho_a+r_j/N_a)/b_j,&\text{if slot $s$ has label $j$,}\\
 r_j/(N_ab_j),&\text{if slot $s$ has another label in class $a$,}\\
 0,&\text{if slot $s$ belongs to another class.}
 \end{cases}
\]
Indeed, each of the $b_j$ jobs in the block receives an equal share of the fraction assigned to type $j$ in that slot. For a fixed job $\ell$, summing over all slots gives $((1-\rho_a)b'_j+r_j)/b_j=1$. For a fixed slot $s$, summing first over the jobs of each block gives back its type fractions from Step~3. Those fractions sum to one. Each slot receives only jobs of its own class, so the prescribed class counts on each machine are respected. Finally, the block-average identity in Step~5 preserves the fractional load of each slot. The load on each machine is therefore at most $k+6$. These formulas describe a feasible solution of the slot LP without constructing a separate variable for every slot and every job.

\paragraph{Step 6. Assign whole jobs.}\label{sec:linear}
We use the slot-rounding lemma from Section~3 (Lemma~\ref{lem:slots}). In the form needed here, it says that a fractional assignment with a prescribed integer number of jobs of each class on each machine can be made integral. It preserves those counts and increases the load of each machine by at most one scaled unit, since the processing times in each class lie in an interval of width one. Section~3 derives this statement from the slot-rounding result of Buchem, Rohwedder, Vredeveld and Wiese~\cite{brvw}.

\emph{First assign jobs to groups of machines.}
Fix a configuration $C$ used on $m_C$ machines. Let $X_{Cx}$ be the total fractional number of jobs of scaled rounded size $x$ assigned to these machines after Step~5. For one such machine, sum the fractions of size $x$ over its slots, using the multiplicities of the slot labels in $C$. Multiply the result by $m_C$. This gives $X_{Cx}$ because Steps~3 and~5 assign the same fractions to slots with the same label.

Reserve $\lfloor X_{Cx}\rfloor$ whole jobs of size $x$ for this group of machines. Write $f_{Cx}=X_{Cx}-\lfloor X_{Cx}\rfloor$ for the remaining fraction. We check the two integer counts required by the rounding lemma.
\begin{itemize}
\item \emph{Supply of size $x$.} If there are $n_x$ retained jobs of size $x$, then $\sum_C X_{Cx}=n_x$. Hence the remaining supply is the integer
\[
\sum_C f_{Cx}=n_x-\sum_C\lfloor X_{Cx}\rfloor.
\]
\item \emph{Slots of class $a$ in group $C$.} Let $c_{Ca}$ be the number of class-$a$ slots on one machine with configuration $C$. The $m_C$ machines have $m_Cc_{Ca}$ such slots, all fractionally filled. After the reservation their remaining number is the integer
\[
h_{Ca}=m_Cc_{Ca}-\sum_{x\in(a,a+1]}\lfloor X_{Cx}\rfloor
=\sum_{x\in(a,a+1]}f_{Cx}.
\]
\end{itemize}
The second equality also gives a feasible fractional assignment to the remaining slots. If $h_{Ca}>0$, give each of these slots fraction $f_{Cx}/h_{Ca}$ of each size $x$ in the class. The fractions sum to one per slot and use exactly $f_{Cx}$ units of each size across the group. If $h_{Ca}=0$, all the corresponding fractions are zero.

For each size $x$, let $R_x=\sum_C f_{Cx}$. If $R_x>0$, represent its remaining supply by $R_x$ individual jobs of size $x$. In each residual slot divide its fraction of size $x$ equally among those jobs. Each receives total fraction $\sum_C f_{Cx}/R_x=1$. If $R_x=0$, there is no remaining job of that size. The resulting fractional assignment has exactly $h_{Ca}$ class-$a$ slots in group $C$.

Apply Lemma~\ref{lem:slots} to these residual jobs, treating the $m_C$ machines with configuration $C$ as a single machine for this application. The fractional residual load of this group is $\sum_x f_{Cx}x$. The lemma preserves its integer class counts and gives it residual load at most $\sum_x f_{Cx}x+1$. The reserved jobs contribute $\sum_x\lfloor X_{Cx}\rfloor x$. Adding these two loads gives at most $\sum_x X_{Cx}x+1$. By Step~5, the sum before adding one is at most $m_C(k+6)$. After adding back the reserved jobs, the group has exactly $m_Cc_{Ca}$ whole jobs of each class $a$. Its total scaled load is at most
\[
m_C(k+6)+1.
\]
The additive one is incurred once for the whole group.

This application is small. If $K$ configurations and $S$ distinct rounded sizes occur, the number of jobs given to the lemma is $\sum_{C,x}f_{Cx}\le KS$, since each $f_{Cx}<1$. Step~1 gives $K\le2^{O(k)}$. By Lemma~\ref{lem:classes}, part~2, each size group contains at most $5k$ distinct rounded sizes. There are at most $1+\lfloor\log_2 k\rfloor$ powers of two $u\le k$, so $S\le5k(1+\lfloor\log_2 k\rfloor)$. Thus the lemma is applied to at most $2^{O(k)}$ jobs.

\emph{Now assign the jobs of each group to its individual machines.}
Start the $m_C$ individual machines of group $C$ with zero load. For each class $a$, partition its $m_Cc_{Ca}$ jobs arbitrarily into $c_{Ca}$ sets of exactly $m_C$ jobs. One round assigns all the jobs of one set, one to each machine. Keep the loads accumulated in earlier rounds, including rounds for earlier classes. In each round, give the largest job to the least-loaded machine, the second largest to the second least-loaded machine, and so on. Every machine receives one job in the round. Coffman and Sethi~\cite{coffman-sethi} used this assignment rule within each rank of their scheduling algorithm. Algorithm~1 of Vilà and Pereira~\cite{vila-pereira} applies it to prescribed sets of jobs, with one job from each set assigned to each machine. Here the set for one round consists of $m_C$ jobs from a single class $a$, so its largest and smallest scaled processing times differ by at most one.

We claim that the loads of any two machines in this group differ by at most one after every round. Initially both loads are zero. Suppose their loads before a round are $L_1\le L_2$ with $L_2-L_1\le1$. The jobs they receive have sizes $x_1\ge x_2$. Both jobs belong to the same class, so $x_1-x_2\le1$. Their new load difference in absolute value is
\[
\bigl|(L_2-L_1)-(x_1-x_2)\bigr|\le1,
\]
because both parenthesized differences belong to $[0,1]$. This proves the claim by induction.

After all rounds, each machine has received exactly $c_{Ca}$ jobs of each class $a$. The minimum load is at most the group average. Since the maximum and minimum loads differ by at most one, the maximum is at most the group average plus one. Using the bound on the total load of the group gives
\[
\frac{m_C(k+6)+1}{m_C}+1=k+7+\frac1{m_C}\le k+8.
\]
Every retained rounded job has now been assigned to an individual machine.

\paragraph{Step 7. Return to the original processing times and insert the small jobs.}
For each assigned scaled rounded size $x$, take the next original job from the list for rounded processing time $x\Delta$. The assignment uses exactly the multiplicity of each size, so every retained job is taken exactly once. Running job $j$ for its original processing time $p_j\le p'_j$ can only decrease the load. The retained makespan is therefore at most $(k+8)\Delta$, and in particular at most the bound $(k+9)\Delta$ used below.

Let $P=\sum_jp_j$ be the total processing time of all original jobs. Insert each job set aside in Section~2 on a machine whose current load is at most $P/m$. Such a machine exists while any job remains, since the work already assigned is then strictly less than $P$. Each inserted job has processing time at most $\varepsilon T_0$. Immediately after its insertion the load of its machine is therefore at most $P/m+\varepsilon T_0$.

For a machine that receives small jobs, apply this bound to its last insertion. A machine that receives none keeps its retained-job bound. The final makespan satisfies
\[
C_{\max}\le\max\left\{(k+9)\Delta,\;\frac Pm+\varepsilon T_0\right\}.
\]

\subsection{Approximation ratio}\label{sec:time}
Recall that $T_0=\max\{P/m,p_{\max}\}\le\OPT$ and $k=\lceil13/\varepsilon\rceil$. Section~2 selects an accepted candidate $T\le(1+1/k)\OPT$. Indeed, either $T=T_0$, or the preceding candidate was rejected and hence lies below $\OPT$. Consecutive candidates differ by $T_0/k$.

Since $\Delta=(1+1/k)T/k$, the first term in the makespan bound satisfies
\[
(k+9)\Delta\le (1+9/k)(1+1/k)^2\OPT\le (1+13/k)\OPT\le (1+\varepsilon)\OPT.
\]
For the middle inequality, expanding the product gives $1+11/k+19/k^2+9/k^3\le1+13/k$ for $k\ge13$. The second term satisfies
\[
P/m+\varepsilon T_0\le(1+\varepsilon)\OPT,
\]
because both $P/m$ and $T_0$ are lower bounds on $\OPT$. This proves the approximation ratio.

\subsection{Running time}\label{sec:runtime}
We distinguish the work on multiplicities from the work on the explicit job list.

\emph{Work on multiplicities.}
The binary search uses $O(\log(2k))$ candidates. By Section~5, their tables can be computed in $2^{O(k)}\poly(\log(2n))$ arithmetic operations. Step~1 makes two additions per used internal row. Steps~3--5 compute fractions for each distinct slot label, and Step~6 forms one number $X_{Cx}$ for each pair of a used configuration and a rounded size. The residual rounding instance has at most $2^{O(k)}$ jobs. Lemma~\ref{lem:slots} runs in polynomial time on this residual instance. Appendix~\ref{sec:pivot} gives an alternative implementation using integer arithmetic, with the same running-time bound.

\emph{Work on the explicit job list.}
Recall that $P=\sum_jp_j$, $p_{\max}=\max_jp_j$, $T_0=\max\{P/m,p_{\max}\}$, and $a_0=T_0/k$. For each retained job $j$, Section~2 uses the interval $[2^s a_0,2^{s+1}a_0)$ containing $p_j$, where $s$ is a nonnegative integer. To find it, compute $t=\lfloor p_j/a_0\rfloor$. Since $a_0<p_j\le T_0$, we have $1\le t\le k$. A table computed once for $t=1,\ldots,k$ gives the largest power of two $2^s\le t$. Then $2^sa_0\le p_j<2^{s+1}a_0$.

Put $g=T_0/k^2=a_0/k$. The rounding increment in this interval is $2^sa_0/k=2^sg$. Thus $p'_j=q_jg$ for a positive integer $q_j$. Section~2 gives $p'_j\le(1+1/k)p_j\le(1+1/k)T_0$. Dividing by $g$ gives $q_j\le k^2+k$. We append job $j$ to list $q_j$. Initializing the lists and processing all jobs takes $O(k^2+n)$ operations.

For the rounds in Step~6, measure rounded processing times and machine loads in units of $g$. Their order is the same as in scaled units, since both units are positive. Each machine of configuration $C$ receives one job per round and has $\sum_a c_{Ca}$ rounds. Its initial configuration had one slot for each such job, each of scaled size greater than one, and total scaled load at most $k+4$. Hence $\sum_a c_{Ca}\le k+4$. After any round its rounded load in units of $g$ is a sum of at most $k+4$ integers, each at most $k^2+k$. This sum is an integer between zero and $(k+4)(k^2+k)$.

In one round, take the next $m_C$ jobs of the chosen class. Use counting sort to order their integer processing times in decreasing order and the $m_C$ integer machine loads in increasing order. Match the two lists position by position and update each load by adding the assigned processing time. Counting sort takes time linear in the list length plus the range of integer values~\cite{clrs}. Thus the two sorts and the $m_C$ assignments cost $O(m_C+k^3)$ operations. Each round assigns exactly $m_C$ jobs, so the sum of the $m_C$ terms over all rounds and groups is the number of retained jobs, at most $n$. There are at most $k+4$ rounds per used configuration and at most $2^{O(k)}$ used configurations. Consequently the sum of the $O(k^3)$ terms is $2^{O(k)}$, and all rounds together take $O(n)+2^{O(k)}$ operations.

Finally, the insertion of the small jobs needs only one scan of the machines. Stay on the current machine while its load is at most $P/m$, and advance when its load exceeds $P/m$. Loads only increase, so each machine is passed at most once. With $m\le n$, this takes $O(n)$ operations.

Combining the bounds gives $O(n)+2^{O(k)}\poly(\log(2n))$. For any fixed $c$, the inequality $2AB\le A^2+B^2$, applied to $A=2^{O(k)}$ and $B=\log^c(2n)$, bounds the product by $2^{O(k)}+O(n)$. Since $k=\lceil13/\varepsilon\rceil$, the arithmetic running time is
\[
2^{O(1/\varepsilon)}+O(n).
\]
For binary input, let $|I|$ be the total encoding length of the scheduling instance and the rational accuracy parameter $\varepsilon$. Appendix~\ref{sec:pivot} implements the reconstruction with integers and accounts for the cost of the input scans and of the computations on rounded sizes. With schoolbook arithmetic on a logarithmic-cost random-access machine, the total number of bit operations is
\[
2^{O(1/\varepsilon)}+O(|I|^3).
\]

\section{A lower bound from the reduction of Chen, Jansen, and Zhang}\label{sec:hard}

Using the reduction of Chen, Jansen, and Zhang~\cite{cjz}, Jansen~\cite[Theorem~13.1]{jansen-eptas} proved that, under SH, for every fixed $0<\delta<1$ there is no deterministic $(1+\varepsilon)$-approximation scheme for $\Pmax$ with bit running time $2^{O((1/\varepsilon)^{1-\delta})}+|I|^{O(1)}$.

\begin{corollary}[Consequence of Chen, Jansen, and Zhang~\cite{cjz}]\label{thm:lower}
Assume SH. For every fixed $0<\delta<1$, there is no deterministic $(1+\varepsilon)$-approximation scheme for $\Pmax$ with positive integer processing times and bit running time
\[
 2^{O((1/\varepsilon)^{1-\delta})}|I|^{O(1)} ,
\]
where $|I|$ is the total binary input length, including $\varepsilon$.
\end{corollary}
\begin{proof}
For fixed $c,s>0$, set $F=2^{c(1/\varepsilon)^{1-\delta}}$ and $P=|I|^s$. Since $FP\le (F^2+P^2)/2$, a scheme with the stated product running time would also satisfy the additive bound excluded by Theorem~13.1, since squaring $F$ doubles $c$, and squaring $P$ doubles $s$.
\end{proof}

\section{Conclusion and open questions}\label{sec:conclusion}
For identical machines the time needed by the scheme is $2^{O(1/\varepsilon)}+O(n)$ in the arithmetic model. The exact processing-time class totals are the invariant that makes recovery possible. The error in the count of an individual type is measured at a single depth, which is essential when the number of machines is arbitrarily large.

By Corollary~\ref{thm:lower}, SH excludes a bit running time of $2^{O((1/\varepsilon)^{1-\delta})}|I|^{O(1)}$ for every fixed $0<\delta<1$. It remains open whether the exponent $O(1/\varepsilon)$ in the upper bound can be reduced to $o(1/\varepsilon)$.

A further question concerns uniform machines, where job $j$ requires time $p_j/s_i$ on a machine of speed $s_i$. The reconstruction proof here distributes jobs among machines of the same capacity. Can a corresponding reconstruction give a $2^{O(1/\varepsilon)}$-time dependence on accuracy for arbitrary machine speeds?

\appendix
\section{An integer implementation of the slot-rounding step}\label{sec:pivot}

Section~\ref{sec:recover} constructs a schedule from an accepted candidate makespan $T$. After Step~5, every retained rounded job has been assigned fractionally, and the scaled load of each machine is at most $k+6$. We give an alternative implementation of Step~6. It computes the number of whole jobs to reserve by integer division and applies the first stage of the slot-rounding algorithm of Buchem, Rohwedder, Vredeveld, and Wiese~\cite{brvw} to the remaining jobs. The fractional assignment from Step~5 serves as a proof that the required load bounds are feasible.

We show that this implementation gives the same scaled load bound $k+8$ for the retained jobs and preserves the running time of the algorithm.

\subsection{Express the rounded processing times as integers}

Fix the accepted candidate $T_i=(1+i/k)T_0$, where $0\le i\le k$. Recall from Section~\ref{sec:prep} that every rounded processing time $p'_j$ is an integer multiple of $g=T_0/k^2$. Write $p'_j=q_jg$, where $q_j$ is a positive integer. Since
\[
\Delta=\frac{(1+1/k)T_i}{k}=\frac{(k+i)(k+1)T_0}{k^3},
\]
the scaled processing time of job $j$ is
\[
p''_j=\frac{p'_j}{\Delta}=\frac{kq_j}{(k+i)(k+1)}.
\]
Thus all retained rounded processing times can be written with a common denominator. Put $D=(k+i)(k+1)$ and give job $j$ the integer processing time
\[
s_j=Dp''_j=kq_j.
\]
Multiplication by $D$ preserves the order of the processing times and multiplies every load by $D$. In particular, a job belongs to class $a$ precisely when
\[
aD<s_j\le (a+1)D.
\]
Two jobs of the same class therefore differ in integer processing time by less than $D$. An additive load increase of $D$ in these units corresponds to an increase of one in the scaled units of Section~\ref{sec:recover}.

\subsection{Reserve whole jobs by integer division}

Fix a configuration $C$ used on $m_C$ machines. We call these machines together \emph{group $C$}. Let $x$ be a distinct scaled rounded processing time, and let $n_x$ be its multiplicity. All jobs of size $x$ belong to one block of Section~\ref{sec:means}. Let $j$ denote the representative type of that block, and let $a$ be its processing-time class.

Recall that $b_j$ is the multiplicity of representative type $j$ and $b'_j$ is the number of slots labeled $j$ in the selected leaf assignments. On one machine of configuration $C$, let $C_j$ be the number of slots labeled $j$ and let $c_{Ca}$ be the total number of slots of class $a$. Thus $c_{Ca}=\sum_{t:\,a(t)=a}C_t$. Over all machines there are $N_a$ slots of this class, equal to the number of class-$a$ jobs.

Put $d_a=2u(a)$. Step~3 of Section~\ref{sec:recover} keeps the fraction $(d_a-1)/d_a$ of type $j$ in each of its $b'_j$ slots. Hence its remaining supply is
\[
b_j-\frac{d_a-1}{d_a}b'_j=\frac{R_j}{d_a},
\qquad R_j=d_ab_j-(d_a-1)b'_j.
\]
Here $R_j$ is a nonnegative integer by Step~3. The remaining supply is distributed equally over the $N_a$ slots. Thus one machine of configuration $C$ receives the following total amount of type $j$:
\[
C_j\frac{d_a-1}{d_a}+c_{Ca}\frac{R_j}{d_aN_a}.
\]
Step~5 assigns the proportion $n_x/b_j$ of this amount to size $x$. Multiplying by $m_C$ gives the fractional number $X_{Cx}$ of jobs of size $x$ assigned to all machines of configuration $C$.

We reserve $z_{Cx}=\lfloor X_{Cx}\rfloor$ whole jobs of size $x$ for these machines. The preceding calculation gives the explicit formula
\begin{equation}\tag{A.1}\label{eq:integer-reservation}
z_{Cx}=\left\lfloor
\frac{m_Cn_x\bigl[C_j(d_a-1)N_a+c_{Ca}R_j\bigr]}{b_jd_aN_a}
\right\rfloor .
\end{equation}
Both the numerator and the denominator are integers, and the denominator is positive because size $x$ occurs. Thus one integer division gives $z_{Cx}$.

\subsection{Applying the slot-rounding result of Buchem et al.}

We use the first stage of the slot-rounding algorithm in Section~3.1 of the full version of Buchem et al.~\cite{brvw}. Suppose each machine has a prescribed integer number of slots of each processing-time class. Suppose a fractional assignment assigns every job in full, fills each slot with fractions of jobs from its class, and satisfies a prescribed upper load bound on each machine. For classes of width $D$, their first stage assigns whole jobs, preserves all class counts, and exceeds each upper bound by at most $D$. Their Lemma~8 gives the required same-class swap and their Lemma~10 proves termination. Their Lemma~11 includes lower load bounds as well. Here we need only upper bounds.

In this application, one machine in their result is the entire group $C$ of $m_C$ machines. Only jobs left after the reservations in~\eqref{eq:integer-reservation} participate. We verify the supplies, slot counts and upper bounds.

\paragraph{1. The remaining jobs.}
Fix a size $x$. Step~5 assigns each of the $n_x$ jobs of this size in full, so $\sum_C X_{Cx}=n_x$. Since $z_{Cx}\le X_{Cx}$, we have $\sum_C z_{Cx}\le n_x$. Hence we can reserve distinct whole jobs from the list for $x$. The number of jobs left on this list is the nonnegative integer
\[
R_x=n_x-\sum_C z_{Cx}.
\]
Put $f_{Cx}=X_{Cx}-z_{Cx}$. Summing these amounts over all groups gives $\sum_C f_{Cx}=R_x$. If $R_x>0$, assign fraction $f_{Cx}/R_x$ of each remaining job of size $x$ to group $C$. Each job receives total fraction one across the groups, and group $C$ receives exactly $f_{Cx}$ units of size $x$. If $R_x=0$, all the nonnegative amounts $f_{Cx}$ are zero.

\paragraph{2. The remaining slots on group $C$.}
Fix a class $a$. Each of the $m_C$ machines in this group has $c_{Ca}$ slots of class $a$. Before the reservations, Step~5 fills each of these slots with fractions of class-$a$ jobs summing to one. Counting the same assignment by processing time gives
\[
\sum_{x\in(a,a+1]}X_{Cx}=m_Cc_{Ca}.
\]
Each reserved job of class $a$ uses one such slot. The reservations use exactly $\sum_{x\in(a,a+1]}z_{Cx}$ slots, and this number is at most $m_Cc_{Ca}$ because $z_{Cx}\le X_{Cx}$ for every $x$. Subtracting the occupied slots leaves exactly
\[
 h_{Ca}=m_Cc_{Ca}-\sum_{x\in(a,a+1]}z_{Cx}\ge0
\]
slots to fill. This is an integer. It is zero when the reservations use every slot of this class on the group.

The fractional assignment from part~1 fills exactly these slots, since
\[
\sum_{x\in(a,a+1]} f_{Cx}
=\sum_{x\in(a,a+1]} X_{Cx}-\sum_{x\in(a,a+1]}z_{Cx}
=h_{Ca}.
\]
For $h_{Ca}>0$, divide the fraction of each class-$a$ job assigned to group $C$ equally among its $h_{Ca}$ remaining class-$a$ slots. The fractions in each slot sum to $h_{Ca}/h_{Ca}=1$. For $h_{Ca}=0$, all the corresponding fractions are zero.

\paragraph{3. The upper load bound for group $C$.}
The reserved jobs contribute integer load $W_C=\sum_x z_{Cx}Dx$ to group $C$. Before the reservations, Step~5 gives each of the $m_C$ machines scaled load at most $k+6$. In integer units, the total fractional load of the group is therefore at most $m_CD(k+6)$. We deduct the reserved load and prescribe
\[
 U_C=m_CD(k+6)-W_C
\]
as the upper bound for the remaining jobs alone. Indeed, their fractional load satisfies
\[
\begin{aligned}
\sum_x f_{Cx}Dx
 &=\sum_x (X_{Cx}-z_{Cx})Dx\\
 &=\sum_x X_{Cx}Dx-W_C\\
 &\le m_CD(k+6)-W_C=U_C.
\end{aligned}
\]
The left-hand side is nonnegative, so $U_C$ is a nonnegative integer.

\paragraph{Application of the first stage.}
Parts~1--3 give a feasible fractional assignment, exactly $h_{Ca}$ remaining slots of each class $a$ on group $C$, and fractional load at most $U_C$. In the proof of Buchem et al., the class width $\eta p_{\max}$ bounds the load gained in a same-class swap. Here the classes are $(aD,(a+1)D]$, so that bound is $D$. Start their first stage with any placement of whole remaining jobs in slots of their own class. Such a placement exists since $\sum_C h_{Ca}=\sum_{x\in(a,a+1]}R_x$. The fractional assignment above supplies the feasibility hypothesis for their search. The swap decisions use integer job sizes, current integer loads and integer upper bounds. The resulting group $C$ receives exactly $h_{Ca}$ whole remaining jobs of each class $a$, with residual load at most $U_C+D$.

After the reserved jobs are returned, the total load of group $C$ is at most
\[
W_C+U_C+D=m_CD(k+6)+D.
\]
The group also has exactly $m_Cc_{Ca}$ whole jobs of every class $a$. We can therefore distribute its jobs among its individual machines by the rounds of Section~\ref{sec:recover}. Each round assigns jobs of one class in decreasing order of size to machines in increasing order of current load. Since two jobs in the round differ by at most $D$, the argument of Step~6 shows that the final machine loads in the group differ by at most $D$. The maximum load is consequently at most the group average plus $D$, which gives
\[
\frac{m_CD(k+6)+D}{m_C}+D=D\left(k+7+\frac1{m_C}\right)\le D(k+8).
\]
Dividing by $D$ gives the scaled load bound $k+8$ used in Section~\ref{sec:recover}. Step~7 then returns to the original processing times and inserts the jobs set aside. The approximation ratio remains $1+\varepsilon$.

\subsection{Running time}

Let $K$ be the number of used configurations and $S$ the number of distinct scaled rounded sizes. Section~\ref{sec:recover} gives $K\le 2^{O(k)}$ and $S=O(k\log(2k))$. Formula~\eqref{eq:integer-reservation} requires a constant number of integer operations for each of the $KS$ pairs $(C,x)$. Its operands have $O(\log(2n)+\log(2k))$ bits, since the formula contains only a constant number of products of job counts, machine counts, and integers polynomial in $k$.

Let $R$ denote the number of remaining jobs on which the swap algorithm operates. Since $z_{Cx}=\lfloor X_{Cx}\rfloor$,
\[
R=\sum_{C,x}(X_{Cx}-z_{Cx})\le KS=2^{O(k)}.
\]
In the full version of Buchem et al.~\cite{brvw}, Lemma~8 bounds the work to find a swap by $O(R^2)$, and Lemma~10 bounds the number of first-stage swaps by $O(R^3)$. Thus even the direct implementation takes $O(R^5)=2^{O(k)}$ operations for $R\ge1$. If $R=0$, the reservations already assign all jobs to configuration groups.

The rounds on individual machines and the final scan of the original jobs are those of Section~\ref{sec:recover}. Hence the arithmetic running time remains $2^{O(1/\varepsilon)}+O(n)$.

\paragraph{Binary input and the accuracy parameter.}
Write $\varepsilon=e/f$ with positive binary integers $e\le f$. Let $B$ be the encoding length of the scheduling instance and $E$ the encoding length of $e$ and $f$. We use $|I|$ for the total input length, including these two integers. In particular, $n\le B\le |I|$. We charge for the bit lengths of operands and addresses on a random-access machine and use schoolbook multiplication and division.

Recall that $P=\sum_jp_j$ and put $A=\max\{P,mp_{\max}\}$, so $T_0=A/m$. Since $m\le n$, we have $A\le np_{\max}$. Thus $A$ has $O(\log(2n)+\log(2p_{\max}))$ bits. Computing $P$ and $p_{\max}$ requires one scan of the input. We use $e$ and $f$ to compute two integers:
\[
 k=\left\lceil\frac{13f}{e}\right\rceil,\qquad
 \tau=\left\lfloor\frac{eA}{fm}\right\rfloor .
\]
These two computations cost $O((B+E)^2)$ bit operations. Since each $p_j$ is an integer, $p_j\le\varepsilon T_0$ holds exactly when $p_j\le\tau$. We therefore compute $\tau$ once and use this integer comparison for every job. All subsequent operations use $k$ and $\tau$ independently of the original representation of $e/f$.

For a retained job in the interval with lower endpoint $2^sT_0/k$, the rounding coefficient of Section~2 is $\lceil mk^2p_j/(2^s A)\rceil$. Hence the computations on the explicit job list use integers of $O(B+\log(2k))$ bits, including the final comparisons of machine loads with $P/m$. The job lists and machine arrays can be addressed separately from the configuration tables. Even charging $O(k+\log(2n))$ bits per address in the latter tables, the $O(n)$ operations charged to jobs and machines in these scans and in the redistribution rounds cost $O(n(B+k)^2)$ bit operations. This is $O(B^3)+2^{O(k)}$: use $n\le B$, $(B+k)^2\le2B^2+2k^2$ and $2nk^2\le n^2+k^4$.

For computations on multiplicities, the common factor $T_0$ cancels: a rounded processing time has scaled value $kq_j/D$ with $q_j\le k^2+k$. A block containing $b$ jobs has mean with denominator dividing $Db$, where $b\le n$. A leaf assignment tests loads formed from at most $25(k+4)$ jobs, so even the product of their denominators has bit length polynomial in $k$ and $\log(2n)$. Counts and the products in~\eqref{eq:integer-reservation} also have bit lengths polynomial in these quantities. Charging for these lengths in the table computations, residual rounding and the per-round counting-sort overhead gives at most $2^{O(k)}\log^c(2n)$ bit operations for a fixed constant $c$. The inequality $2uv\le u^2+v^2$ separates these factors, and $\log^{2c}(2n)=O(n)$. This work therefore costs $2^{O(k)}+O(n)$ bit operations.

Combining the bounds gives $2^{O(k)}+O(B^3+(B+E)^2)$. In particular, since $k=\lceil13/\varepsilon\rceil$, the total number of bit operations is
\[
 2^{O(1/\varepsilon)}+O(|I|^3).
\]

\end{document}